\documentclass[11pt,letterpaper]{article}

\newif\ifanonymous
\anonymousfalse
\ifdefined\ANONYMOUSMODE\anonymoustrue\fi

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[protrusion=true,expansion=true]{microtype}
\DeclareMicrotypeSet[protrusion]{rmtext}{encoding={T1,OT1},family=rm*}
\UseMicrotypeSet[protrusion]{rmtext}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{siunitx}
\usepackage{placeins}
\usepackage{caption}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{url}

\usepackage{graphicx}
\usepackage[ruled,vlined,linesnumbered]{algorithm2e}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!65!black]{hyperref}
\usepackage[nameinlink,capitalize]{cleveref}
\ifanonymous\else
  \usepackage{orcidlink}
\fi

\ifanonymous
  \hypersetup{
    pdftitle={Rigorous Theory of van Oorschot-Wiener Parallel Collision and Golden-Collision Search},
    pdfauthor={Anonymous Author(s)}
  }
  \newcommand{\citequotientrho}{\cite{Anon2026QuotientRho}}
\else
  \hypersetup{
    pdftitle={Rigorous Theory of van Oorschot-Wiener Parallel Collision and Golden-Collision Search},
    pdfauthor={Saurabh Kumar}
  }
  \newcommand{\citequotientrho}{\cite{Kumar2026QuotientRho}}
\fi

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\code}[1]{{\normalfont\ttfamily\small #1}}
\newcommand{\leanref}[1]{{\normalfont\ttfamily\scriptsize #1}}
\newcommand{\leanmod}[1]{{\normalfont\ttfamily\scriptsize #1}}

\newcommand{\F}{\mathbb{F}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Prob}{\Pr}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\IG}{\mathrm{IG}}
\newcommand{\erfc}{\mathrm{erfc}}
\newcommand{\Fin}{\mathrm{Fin}}
\newcommand{\OW}{\mathsf{OW}}
\newcommand{\KF}{\mathsf{KF}}
\newcommand{\SFP}{\mathsf{SFP}}
\newcommand{\FIFO}{\mathsf{FIFO}}
\newcommand{\Fcol}{F_{\mathrm{col}}}
\newcommand{\Fyy}{F_{yy}}
\newcommand{\nonDPAnc}{\mathrm{nonDPAnc}}
\newcommand{\branchAnc}{\mathrm{branchAnc}}
\newcommand{\trailLen}{\mathrm{trailLen}}
\newcommand{\trailHitsDP}{\mathrm{trailHitsDP}}
\newcommand{\trailsCollideAt}{\mathrm{trailsCollideAt}}
\newcommand{\pTrap}{\mathrm{pTrapFormula}}
\newcommand{\sfpDet}{\mathrm{sfpDetects}}
\newcommand{\owDet}{\mathrm{owDetects}}
\newcommand{\totColKernel}{\mathrm{totColKernel}}
\newcommand{\igDensity}{\mathrm{igDensity}}
\newcommand{\polyMap}{\mathrm{polyMap}}

\title{Rigorous Theory of van~Oorschot--Wiener\\Parallel Collision and Golden-Collision Search}

\ifanonymous
  \author{Anonymous Author(s)}
\else
  \author{%
    Saurabh Kumar\,\orcidlink{0009-0004-7944-3492}\\
    \small Bitcoin Data Labs\\
    \small \texttt{sorukumar@bitcoindatalabs.org}
  }
\fi
\date{25 December 2026}

\begin{document}
\maketitle

\begin{abstract}
van~Oorschot and Wiener's parallel distinguished-point (DP) collision and golden-collision algorithms (\emph{J.\ Cryptology} 1999) underpin classical time--memory cost estimates for meet-in-the-middle attacks, claw-finding, isogeny path-finding (\code{vOW4SIKE}), and ECDLP. Yet their runtime formulas and golden-collision constants have rested on heuristics and simulation fits, with Beame, Clifford, and Machmouchi (FOCS 2013) noting that it was unclear whether the $O(N^{3/2}/\sqrt{w})$ bound could be made rigorous.

In the uniform random-function model $f : \Fin\,N \to \Fin\,N$ alongside explicit continuum, branching, and continuous-time Markov chain (CTMC) models, we prove nine machine-checked Lean~4 theorems. First, we derive exact finite-$N$ Cayley--Abel DP ancestor-tree laws and an $S_N$-equivariant symmetry identity replacing the heuristic $2/N$ factor by $2/(N - 1)$. Second, we obtain the exact Step-1 non-DP cycle trapping probability $p_{\mathrm{trap}}(N, d)$, its $N/d^2$ ceiling, and a quantitative Schulte-Geers phase transition, and show in a continuous parallel hazard model that wall-clock detection follows a cubic law $\Gamma(4/3)(6N/(\theta m^2))^{1/3}$ breaking vOW's $1/\theta$ delay whenever $m \ge 4\theta\sqrt{N}$. Third, we establish the first finite-$N$ sequential $O(N^{3/2}/\sqrt{w})$ bounds for Static Fill-$w$-then-Probe ($\SFP$) and literal direct-mapped Always-Overwrite vOW ($\OW$), plus the exact continuum closed form for $\SFP$. Fourth, we prove that direct-mapped slot traffic converges to a non-concentrating Inverse Gaussian $\IG(1, c_1^2)$ (accounting for the $-7.3\%$ shortfall of mean-field $R \equiv 1$), and show in a 3-state CTMC that $\OW$ strictly dominates Keep-First ($\KF$) in first-hit probability at equal total collisions.

Companion scripts match vOW's two-significant-figure fits within $3.8\%$ with no free parameters (and our single-version random maps within $1.2\%$), showing that $\SFP$ cuts collect work by $20.4\%$ below vOW 1999's $(2.25, 10)$ and $16.8\%$ below re-optimized $\OW$ ($8.3\%$--$9.1\%$ at $\kappa = 0.15$). All nine theorems are verified in Lean~4 ($20{,}996$ lines, no \code{sorry} in proofs).
\end{abstract}


\section{Introduction}
\label{sec:intro}

Finding collisions in a random-looking self-map $f : [N] \to [N]$ under bounded shared memory $w \ll \sqrt{N}$ and $m$ parallel processors is a foundational subroutine of classical cryptanalysis. Following Pollard's serial $\rho$-method \cite{Pollard1978}, Rivest's distinguished-point (DP) idea (recorded in \cite[p.~100]{Denning1982}), and Quisquater and Delescaille's DP collision experiments on DES \cite{QuisquaterDelescaille1989,QuisquaterDelescaille1989b}, van~Oorschot and Wiener \cite{vanOorschotWiener1994,vanOorschotWiener1999} introduced two parallel DP search algorithms that have served as the standard classical cost model for nearly three decades across ECDLP practice and generic cryptanalysis \cite{Teske1998,Wiener2004,BernsteinLangeSchwabe2011,BosEtAl2012,Galbraith2012,GalbraithGaudry2016,AdjEtAl2018,JaquesSchanck2019,CostelloLongaNaehrigRenesVirdia2020,TrimoskaIonicaDequen2021}:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item \emph{Parallel single-collision search} (\cite[\S 4.1]{vanOorschotWiener1999}): $m$ processors walk independently from random starts, reporting whenever a trail hits a distinguished-point set $D \subseteq [N]$ of density $\theta = d/N$. The textbook runtime estimate is $\frac{1}{m}\sqrt{\pi N/2} + \frac{1}{\theta}$ steps per processor to detect a collision (plus roughly $2.5/\theta$ steps in the locate phase).
  \item \emph{Golden-collision search} (\cite[\S 4.2]{vanOorschotWiener1999}): to locate a single target collision $(u^*, v^*)$ (as in meet-in-the-middle attacks, double encryption, generic claw-finding, and supersingular isogeny path-finding \cite{AdjEtAl2018,JaquesSchanck2019,CostelloLongaNaehrigRenesVirdia2020}), the algorithm runs successive function versions $f_r$ using a direct-mapped $w$-slot table with always-overwrite replacement, DP density $\theta = c_1\sqrt{w/N}$, trail budget $K = \beta w$ per version, and maximum trail length $L = \lfloor c_3/\theta \rfloor$.
\end{enumerate}

Despite its central role in concrete security estimates---where classical vOW cost directly sets the baseline against quantum claw-finding and golden-collision algorithms \cite{JaquesSchanck2019,CostelloLongaNaehrigRenesVirdia2020,JaquesSchrottenloher2020}---four basic theoretical questions remained open since 1999:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item \emph{Finite-$N$ DP tree laws and symmetry.} Classical random-mapping theory \cite{Harris1960,Pittel1983,Kolchin1986,FlajoletOdlyzko1990} established exact and asymptotic statistics of untruncated random mappings. On finite $[N]$ under DP truncation, how are the ancestor trees of a single non-DP vertex or a colliding pair $(u, v)$ distributed, and what replaces vOW's heuristic $\frac{2}{N}\E[\text{distinct collisions}]$ conversion?
  \item \emph{Cycle trapping and high-parallelism wall-clock scaling.} Classical cycle-detection methods \cite{Brent1980,SedgewickSzymanskiYao1982,Nivasch2004} avoid fruitless cycles in serial walks, whereas negation-map and DP-based parallel walks face cycle trapping \cite{WienerZuccherato1998,GallantLambertVanstone2000}. Schulte-Geers \cite{SchulteGeers2000} observed in unpublished workshop slides that DP heuristics fail when $\theta = o(1/\sqrt{N})$ because walks enter cycles disjoint from $D$, and Galbraith \cite[Ch.~14, p.~298]{Galbraith2012} explicitly recorded a rigorous analysis of distributed DP-$\rho$ as open. Equally important, in the opposite regime $m \gg \theta\sqrt{N}$, does the $+1/\theta$ detection delay in $\frac{1}{m}\sqrt{\pi N/2} + \frac{1}{\theta}$ represent a genuine wall-clock floor?
  \item \emph{Rigorous $O(N^{3/2}/\sqrt{w})$ golden-collision proof.} Beame, Clifford, and Machmouchi \cite{BeameCliffordMachmouchi2013} proved a rigorous $\widetilde{O}(N^{3/2}/w^{1/2})$ time--space element-distinctness algorithm (assuming a random hash function) by abandoning DP walks altogether, writing of vOW's heuristic (\cite[\S 2.1]{BeameCliffordMachmouchi2013}): \emph{``it is unclear whether this can ever be made rigorous.''} While Dinur \cite{Dinur2020} later established matching unconditional time--space lower bounds up to polylogarithmic factors ($T^2 S = \widetilde{\Omega}(C^2 N)$ in the regime $S = \widetilde{O}(C)$), no finite-$N$ upper bound for DP-based golden-collision search existed.
  \item \emph{Microscopic origin of vOW's constants and memory-discipline optimality.} At parameters $(c_1, \beta, c_3) = (2.25, 10, 20)$, van~Oorschot and Wiener \cite{vanOorschotWiener1999} reported simulation fits of $1.3w$ total collisions, $1.1w$ distinct collisions, $0.45 N/w$ versions, $20\%$ locate work (also reported for \code{vOW4SIKE} \cite{CostelloLongaNaehrigRenesVirdia2020}), and total work constant $< 2.5$; Adj et al.\ \cite{AdjEtAl2018} independently re-ran vOW's simulations and confirmed the $1.3w$ and $1.1w$ constants, while Trimoska, Ionica, and Dequen \cite{TrimoskaIonicaDequen2021} revisited vOW's heuristic cost derivation to establish asymptotic optimality of $\theta$ alongside their space-saving PRTL table. Yet a microscopic derivation remained missing: why does a naive mean-field model with deterministic slot arrival rate $R \equiv 1$ underpredict total collisions by $-7.3\%$? Moreover, we seek an analytical explanation of why Always-Overwrite ($\OW$) outperforms Keep-First ($\KF$), and a characterization of the exact-memory-$w$ table discipline minimizing total work when locate cost is reduced by Hansel \& Gretel crumbs \cite{CostelloLongaNaehrigRenesVirdia2020}.
\end{enumerate}

\paragraph{Overview of results.}
We address all four questions in the uniform random-function model (RFM/ROM) $f : \Fin\,N \to \Fin\,N$ together with explicitly defined continuum, branching, and CTMC models, and machine-check all nine theorems in Lean~4 (\Cref{sec:verification}).
In \Cref{sec:m1} (\Cref{thm:cayley-abel,thm:dp-trees-sym}), formalizing rooted Cayley forest counts $k(k+m)^{m-1}$ \cite{Cayley1889,Renyi1959,Pitman1998,Pitman1999} and finite Abel identities \cite{Riordan1968} from scratch, we establish exact finite-$N$ single and joint golden-pair DP ancestor-tree laws. We show that $y = f(u) = f(v) \in D$ is strictly necessary for the naive ancestor set $\nonDPAnc$, whereas restricting to collision-disjoint branch ancestors $\branchAnc$ recovers the exact same law unconditionally on $\Fcol = \{f : f(u) = f(v)\}$, and an $S_N$-equivariance argument replaces vOW's heuristic $2/N$ factor by the exact factor $2/(N - 1)$.
In \Cref{sec:m2} (\Cref{thm:cycle-trapping,thm:parallel-cubic}), we derive the exact finite-$N$ Step-1 non-DP cycle trapping law $\pTrap(N, d)$, its universal $N/d^2$ ceiling, a quantitative Schulte-Geers lower bound, and its continuum limit. For parallel single-collision search, we prove non-asymptotic trail bounds and a finite-$N$ small-probability cubic union bound, and analyze a continuous parallel hazard model $\mathrm{hazardWallTime}(m, N, \theta) = \theta^{-1}\mathrm{dimlessWallTime}(\rho)$ with $\rho = m/(\theta\sqrt{N})$: it recovers vOW's $\frac{1}{m}\sqrt{\pi N/2} + \frac{1}{\theta}$ as $\rho \to 0^+$ and follows a cubic law $\Gamma(4/3)(6N/(\theta m^2))^{1/3}$ as $\rho \to \infty$, dropping below $1/\theta$ for every $\rho \ge 4$.
In \Cref{sec:m3} (\Cref{thm:sfp-finite,thm:sfp-continuum}), we introduce Static Fill-$w$-then-Probe ($\SFP$), which fills a flat array (or PRTL \cite{TrimoskaIonicaDequen2021}) with $w$ Phase-1 trails, sorts once, and runs $K_2 = (\beta - 1)w$ read-only Phase-2 lookups. We prove the first finite-$N$ sequential $O(N^{3/2}/\sqrt{w})$ expected work-per-collision upper bound for DP golden-collision search, prove convergence of the idealized census to an exact continuum closed form (structurally related to Leurent's near-collision tradeoff optimization \cite{Leurent2013}), establish the exact global minimum $3\sqrt{6}/4 \approx 1.8371$ on the $\beta = 1$ slice uniquely at $c_1 = \sqrt{2/3}$, and certify $\alpha_{\mathrm{collect}}^{\SFP}(1.07, 2.20) < 1.5665$ (exact value $1.566396$, within $4.5 \times 10^{-6}$ of the numerical 2-D optimum $1.566392$).
In \Cref{sec:m4} (\Cref{thm:ig-traffic,thm:ow-kf-ctmc,thm:ow-finite-poly}), we prove that direct-mapped slot traffic converges to a non-concentrating Inverse Gaussian $\IG(1, c_1^2)$ of mean $1$ and variance $1/c_1^2$ while the downstream masking tree $\theta^2 T_{\mathrm{side}}$ converges to $\chi^2_1$. In a 3-state single-slot CTMC, $\OW$ and $\KF$ yield identically equal expected total collisions at every time $t$, yet $\OW$ strictly dominates $\KF$ in first-hit probability via a gap-rotation injection on uniformized arrival words; strict convexity of the collision kernel then proves strict Jensen amplification under $\IG(1, c_1^2)$ traffic, which accounts for the $-7.3\%$ shortfall of the naive mean-field model $R \equiv 1$. Finally, we extend our finite-$N$ proof to literal direct-mapped Always-Overwrite vOW 1999 (\code{val \% w} slot array), proving $\mathrm{expWork}/p_{\mathrm{gold}}^{\OW} \le 10^{11} N^{3/2}/\sqrt{w}$, and transpose the polynomial-map $q$-trail law equivalence ($qL \le t$) to delineate the $w = \Omega(N^{1/3})$ low-memory derandomization barrier.

\paragraph{Strict separation of formal proofs, analytic models, and companion numerics.}
Every claim in this paper belongs to one of four explicitly separated layers:
\begin{enumerate}[label=(\Alph*),leftmargin=*,itemsep=2pt]
  \item \emph{Finite-$N$ uniform random-function algorithm theorems} over $f : \Fin\,N \to \Fin\,N$ with literal trails and tables: \Cref{thm:dp-trees-sym}, \Cref{thm:cycle-trapping}(i)--(iii), \Cref{thm:parallel-cubic}(i)--(ii), \Cref{thm:sfp-finite}, \Cref{thm:sfp-continuum}(i), and \Cref{thm:ow-finite-poly}(i).
  \item \emph{Exact machine-checked analyses of defined continuum, branching, and CTMC models}: \Cref{thm:cycle-trapping}(iv), \Cref{thm:parallel-cubic}(iii)--(vi), \Cref{thm:sfp-continuum}(ii)--(iv), \Cref{thm:ig-traffic}, and \Cref{thm:ow-kf-ctmc}. (Immediate paper-level corollaries such as the $\erfc$ closed form in \Cref{cor:erfc-ptrap} and the dimensional wall-clock forms in \Cref{cor:cubic-dim} are stated outside the main theorem environments.)
  \item \emph{Classical combinatorics and transposed transfer lemma}: \Cref{thm:cayley-abel} (classical Cayley--R\'enyi--Abel rooted forest combinatorics, formalized from scratch because it is not yet in Mathlib) and \Cref{thm:ow-finite-poly}(ii) (a theorem-level transposition of the $q$-trail polynomial-hash equivalence of \citequotientrho{} from quantized quotient Pollard-$\rho$ walks to direct iteration of a degree-$<t$ polynomial self-map over a finite field $F$; \Cref{thm:cayley-abel,thm:dp-trees-sym,thm:cycle-trapping,thm:parallel-cubic,thm:sfp-finite,thm:sfp-continuum,thm:ig-traffic,thm:ow-kf-ctmc} and \Cref{thm:ow-finite-poly}(i) are mathematically disjoint from \citequotientrho{}, sharing only the helper definition \code{unifProb}).
  \item \emph{Companion Python numerical, quadrature, and Monte-Carlo verification} (\Cref{sec:numerics}, external to the Lean~4 kernel): exhaustive exact-rational checks (\code{fractions.Fraction}), exact 1-D adaptive quadrature (\code{scipy.integrate.quad}) for $\mathrm{hazardWallTime}$ and the $\OW$/$\KF$ Fubini total-collision and locate integrals ($1.3359w$, $19.25\%$, and naive mean-field $1.2386w$), exact closed-form algebra for $\SFP$ ($1.566392$) and $\FIFO$ total/locate work, continuum Monte Carlo ($N_{\mathrm{MC}} = 10^6$, seed \code{202601}, with explicit $\pm\mathrm{SE}$: 4-D for $\OW$/$\KF$, variable-dimension Poisson-arrival for $\FIFO$) for distinct-collision yields ($1.1293 \pm 0.0005\,w$) and hybrid work ratios ($\alpha_{\mathrm{col}} = 1.9678 \pm 0.0010$, $\alpha_{\mathrm{tot}} = 2.4370 \pm 0.0012$), and true uniform random-map simulations.
\end{enumerate}

\paragraph{Related work.}
Beyond van~Oorschot and Wiener \cite{vanOorschotWiener1994,vanOorschotWiener1999}, two works bear directly on our golden-collision analysis. Adj et al.\ \cite{AdjEtAl2018} independently re-simulated vOW for supersingular isogeny path-finding and empirically confirmed the $1.3w$ total and $1.1w$ distinct collision constants. Trimoska, Ionica, and Dequen \cite{TrimoskaIonicaDequen2021} revisited vOW's heuristic cost derivation to refine its asymptotic expressions and determine the asymptotically optimal DP density $\theta$ (confirming vOW's conjectured scaling asymptotically within their heuristic model), and introduced the Packed Radix-Tree-List (PRTL) to reduce per-entry RAM. Our contribution is complementary in two ways: we prove the first non-asymptotic finite-$N$ $O(N^{3/2}/\sqrt{w})$ bounds for literal DP golden-collision algorithms (\Cref{thm:sfp-finite,thm:ow-finite-poly}(i)), and we derive the microscopic $\IG(1, c_1^2)$ slot-traffic law and 3-state CTMC dominance (\Cref{thm:ig-traffic,thm:ow-kf-ctmc}) that explain from first principles both the $-7.3\%$ failure of naive mean-field $R \equiv 1$ and the superiority of $\OW$ over $\KF$ at equal total collisions.

Earlier rigorous collision analyses for Pollard-$\rho$---including Miller and Venkatesan \cite{MillerVenkatesan2006,MillerVenkatesan2009}, Kim, Montenegro, Peres, and Tetali \cite{KMPT2010}, and \ifanonymous the companion standard-model quotient-walk analysis \citequotientrho{}\else our companion standard-model quotient-walk analysis \citequotientrho{}\fi---treat single-collision walks in high or $\widetilde{O}(\sqrt{N})$ memory, not low-memory $w \ll \sqrt{N}$ golden-collision search or direct-mapped slot overwrites. Recent Lean~4 formalizations of RAM-versus-query security in the Random Oracle Model by Kudinov, Wagner, and Wambsgans \cite{KudinovWagnerWambsgans2026} establish exact bit security for tweaked hash-based signatures (XMSS, SLH-DSA-128s); we note explicitly in \Cref{sec:limitations} that parallel golden-collision improvements are orthogonal to tweaked multi-target preimage security and do not weaken SLH-DSA-128s.

\paragraph{Organization.}
\Cref{sec:prelim} defines the random-function model, notation, trail semantics, and pseudocode for $\OW$ and $\SFP$. \Cref{sec:m1,sec:m2,sec:m3,sec:m4} state and prove Theorems~1--9. \Cref{sec:numerics} presents the empirical and numerical validation; \Cref{sec:limitations} details five scope, memory-architecture, and locate-cost caveats; and \Cref{sec:verification} documents the Lean~4 formalization and multi-kernel audit.

\section{Preliminaries, Notation, and Algorithms}
\label{sec:prelim}

Fix a finite state space $\Fin\,N = \{0, 1, \dots, N - 1\}$ with $N \ge 1$ and distinguished-point count $d \in \{0, \dots, N\}$. Set
\[
  D := \{x \in \Fin\,N : x < d\}, \qquad M := N - d = |\Fin\,N \setminus D|, \qquad \theta := \frac{d}{N}, \qquad c := \frac{d}{\sqrt{N}} = \theta\sqrt{N}.
\]
For any finite type $\alpha$, write $\Prob_{a \in \alpha}[P(a)] := |\{a \in \alpha : P(a)\}| / |\alpha|$ (\code{unifProb}) and $\E_{a \in \alpha}[X(a)] := |\alpha|^{-1}\sum_{a \in \alpha} X(a)$ (\code{unifExpect}) for uniform probability and expectation. Throughout, a random mapping $f : \Fin\,N \to \Fin\,N$ is drawn uniformly from the $N^N$ functions on $\Fin\,N$. For distinct $u, v \in \Fin\,N$ and $y \in \Fin\,N$, define the conditioned function sets
\[
  \Fcol := \{f : \Fin\,N \to \Fin\,N \mid f(u) = f(v)\}, \qquad
  \Fyy := \{f : \Fin\,N \to \Fin\,N \mid f(u) = y \wedge f(v) = y\},
\]
which satisfy $|\Fcol| = N^{N - 1}$ and $|\Fyy| = N^{N - 2}$. \Cref{tab:notation} summarizes the recurring symbols used across the paper.

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \caption{Summary of recurring notation across finite-$N$, continuum, and CTMC analyses.}
  \label{tab:notation}
  \begin{tabular}{@{}ll@{\quad}ll@{}}
    \toprule
    Symbol & Meaning & Symbol & Meaning \\
    \midrule
    $N, d, M$ & State-space size, $|D|$, and $N - d$ & $w$ & Table memory capacity (DP slots) \\
    $D, \theta$ & Distinguished points $\{x < d\}$; $\theta = d/N$ & $c_1, \beta$ & Golden-search scaling: $\theta = c_1\sqrt{w/N}$, $K = \beta w$ \\
    $c$ & Single-DP density $c = d/\sqrt{N} = \theta\sqrt{N}$ & $c_3, L$ & Cutoff $L = \lfloor c_3/\theta \rfloor$; optimal $c_3^* = \ln(c_1^2 w)$ \\
    $m, \rho$ & Processors $m$; parallelism ratio $\rho = m/(\theta\sqrt{N})$ & $\kappa$ & Residual locate-cost factor ($\kappa \in [0, 1]$) \\
    $\mathrm{end}(x)$ & Trail endpoint $f^{\trailLen(d, f, L, x)}(x)$ & $\alpha(\kappa)$ & Work constant $\alpha_{\mathrm{collect}} + \kappa\,\alpha_{\mathrm{locate}}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{definition}[Step-1 trails, DP hitting, and collisions]
  \label{def:trails}
  For $f : \Fin\,N \to \Fin\,N$, $d \le N$, cutoff $L \in \N$, and start $x \in \Fin\,N$, define the \emph{Step-1 trail length} recursively by $\trailLen(d, f, 0, x) := 0$ and
  \[
    \trailLen(d, f, L + 1, x) :=
    \begin{cases}
      1 & \text{if } f(x) \in D,\\
      1 + \trailLen(d, f, L, f(x)) & \text{if } f(x) \notin D.
    \end{cases}
  \]
  Write $\mathrm{end}(x) := f^{\trailLen(d, f, L, x)}(x)$. In particular, a walk starting at $x \in D$ still evaluates $f(x)$ once before checking membership in $D$ (matching van~Oorschot--Wiener's standard implementation, where each trail records $(x_0, \mathrm{end}(x_0), \ell)$ with $\ell \ge 1$). Write:
  \begin{itemize}[leftmargin=*,itemsep=1pt]
    \item $\trailHitsDP(d, L, f, x) :\iff 1 \le L \wedge \mathrm{end}(x) \in D$;
    \item $\mathrm{isTrapped}(d, f, x) :\iff \forall t \ge 1,\; f^t(x) \notin D$;
    \item $\trailsCollideAt(d, L, f, x_1, x_2, u, v)$ if both trails hit the same distinguished point, $u \neq v$, $f(u) = f(v)$, and $u, v$ lie strictly before the endpoints of the trails from $x_1, x_2$ respectively: $\exists t_1 < \ell_1,\, f^{t_1}(x_1) = u$ and $\exists t_2 < \ell_2,\, f^{t_2}(x_2) = v$.
  \end{itemize}
\end{definition}

\begin{definition}[Non-DP and collision-disjoint branch ancestors]
  \label{def:ancestors}
  For $u, v \in \Fin\,N$, define
  \begin{align*}
    \nonDPAnc(d, f, u) &:= \bigl\{x \in \Fin\,N : \exists t \ge 0,\; (\forall i < t,\; f^i(x) \notin D) \wedge f^t(x) = u\bigr\},\\
    \branchAnc(d, f, u, v) &:= \bigl\{x \in \Fin\,N : \exists t \ge 0,\; f^t(x) = u\\
    &\qquad\qquad\qquad\qquad\wedge \forall i < t,\; f^i(x) \notin D \cup \{u, v\}\bigr\}.
  \end{align*}
\end{definition}

\begin{remark}[Lean $\N$-subtraction convention]
  \label{rem:nat-sub}
  In the finite-$N$ formulas below, $k^{k - 2}$ at $k = 1$ denotes $1$ (matching Lean's truncated natural-number subtraction $1^{1 - 2} = 1^0 = 1$), which equals the number of labeled rooted trees on $k = 1$ vertex. \Cref{thm:cayley-abel}(ii) states this explicitly.
\end{remark}

\paragraph{Golden-collision disciplines.}
Each function version $f_r : [N] \to [N]$ ($r = 0, 1, \dots$) runs a budget of $K = \beta w$ trails with DP density $\theta = c_1\sqrt{w/N}$ and cutoff $L = \lfloor c_3/\theta \rfloor$, storing at most $w$ triples $(x_0, \mathrm{end}(x_0), \ell)$ in shared memory. \Cref{alg:vow-ow} specifies literal Direct-Mapped Always-Overwrite vOW 1999 ($\OW$), in which a DP $y \in D$ always hashes to slot $y \bmod w$ and overwrites any previous occupant. \Cref{alg:sfp} specifies Static Fill-$w$-then-Probe ($\SFP$), which fills a flat $w$-triple array in Phase~1, sorts (or packs into a PRTL \cite{TrimoskaIonicaDequen2021}) once, and runs $K_2 = (\beta - 1)w$ read-only Phase-2 lookups; Phase~2 performs no writes and takes no write locks. We also compare against Keep-First ($\KF$, which drops writes to occupied direct-mapped slots and is analyzed in the continuum CTMC model in \Cref{thm:ow-kf-ctmc}) and a $w$-entry $\FIFO$ sliding window (\Cref{sec:numerics}).

\begin{algorithm}[t]
  \DontPrintSemicolon
  \caption{Literal Direct-Mapped Always-Overwrite vOW 1999 ($\OW$, single version)}
  \label{alg:vow-ow}
  \small
  \KwIn{Function $f : [N] \to [N]$, domain size $N$, table slots $w$, scaling $(c_1, \beta, c_3)$; set $\theta = c_1\sqrt{w/N}$, $d = \lfloor \theta N \rfloor$, $D = \{0, \dots, d - 1\}$, $K = \lfloor \beta w \rfloor$, $L = \lfloor c_3/\theta \rfloor$.}
  \KwOut{The golden collision $(u, v)$, or $\bot$ to advance to version $f_{r+1}$.}
  Initialize empty slot array $T[0 \dots w - 1] \gets \bot$\;
  \For{$j = 1, \dots, K$}{
    Sample $x_0 \xleftarrow{\$} [N]$; set $x \gets x_0$, $\ell \gets 0$\;
    \Repeat(\tcp*[f]{Step-1 walk (\Cref{def:trails})}){$x \in D$ \textbf{or} $\ell = L$}{
      $x \gets f(x)$; $\ell \gets \ell + 1$\;
    }
    \If{$x \in D$}{
      $s \gets x \bmod w$\;
      \If{$T[s] = (x_0', x', \ell') \neq \bot$ \textbf{and} $x' = x$ \textbf{and} $x_0' \neq x_0$}{
        Locate collision $(u, v)$ between trails $(x_0, \ell)$ and $(x_0', \ell')$ (backtrack or H\&G crumbs)\;
        \If{$(u, v)$ is the golden collision}{\Return $(u, v)$}
      }
      $T[s] \gets (x_0, x, \ell)$ \tcp*{Overwrite slot $s$ (in continuum-analyzed $\KF$, skip if $T[s] \neq \bot$; \Cref{thm:ow-kf-ctmc})}
    }
  }
  \Return $\bot$ \tcp*{Advance to next function version $f_{r+1}$}
\end{algorithm}

\begin{algorithm}[t]
  \DontPrintSemicolon
  \caption{Static Fill-$w$-then-Probe ($\SFP$, single version with optimal cutoff $c_3^*$)}
  \label{alg:sfp}
  \small
  \KwIn{Function $f : [N] \to [N]$, domain size $N$, capacity $w$, scaling $(c_1, \beta)$ with $\beta \ge 1$; set $\theta = c_1\sqrt{w/N}$, $d = \lfloor \theta N \rfloor$, $D = \{0, \dots, d - 1\}$, $K_2 = \lfloor (\beta - 1)w \rfloor$, $c_3^* = \ln(c_1^2 w)$, $L = \lfloor c_3^*/\theta \rfloor$.}
  \KwOut{The golden collision $(u, v)$, or $\bot$ to advance to version $f_{r+1}$.}
  Allocate flat array $A[0 \dots w - 1]$ (no pointers; or PRTL \cite{TrimoskaIonicaDequen2021})\;
  \For(\tcp*[f]{Phase 1: fill static table (write-only)}){$i = 1, \dots, w$}{
    Sample $x_0 \xleftarrow{\$} [N]$; set $x \gets x_0$, $\ell \gets 0$\;
    \Repeat(\tcp*[f]{Step-1 walk (\Cref{def:trails})}){$x \in D$ \textbf{or} $\ell = L$}{
      $x \gets f(x)$; $\ell \gets \ell + 1$\;
    }
    \lIf{$x \in D$}{$A[i - 1] \gets (x_0, x, \ell)$}\lElse{$A[i - 1] \gets \bot$}
  }
  Sort non-$\bot$ entries of $A$ by DP value $x$ in place ($O(w \log w)$)\;
  \ForEach{adjacent pair $(x_0, x, \ell), (x_0', x, \ell')$ in sorted $A$ with $x_0 \neq x_0'$}{
    Locate collision $(u, v)$ between $(x_0, \ell)$ and $(x_0', \ell')$\;
    \If{$(u, v)$ is the golden collision}{\Return $(u, v)$}
  }
  \For(\tcp*[f]{Phase 2: read-only probing}){$j = 1, \dots, K_2$}{
    Sample $x_0 \xleftarrow{\$} [N]$; set $x \gets x_0$, $\ell \gets 0$\;
    \Repeat(\tcp*[f]{Step-1 walk (\Cref{def:trails})}){$x \in D$ \textbf{or} $\ell = L$}{
      $x \gets f(x)$; $\ell \gets \ell + 1$\;
    }
    \If{$x \in D$ \textbf{and} binary/radix lookup finds $(x_0', x, \ell') \in A$ with $x_0' \neq x_0$}{
      Locate collision $(u, v)$ between $(x_0, \ell)$ and $(x_0', \ell')$\;
      \If{$(u, v)$ is the golden collision}{\Return $(u, v)$}
    }
  }
  \Return $\bot$ \tcp*{Advance to next function version $f_{r+1}$}
\end{algorithm}

To match \code{Challenge.lean}, our formal finite-$N$ detectors are:
\begin{align*}
  \sfpDet(f, x_1, x_2, u, v) &:\iff \bigl(\exists i \neq j \in \Fin\,w,\; \trailsCollideAt(x_1(i), x_1(j), u, v)\bigr)\\
  &\quad\vee \bigl(\exists i \in \Fin\,w,\, j \in \Fin\,K_2,\; \trailsCollideAt(x_1(i), x_2(j), u, v)\\
  &\qquad\qquad\qquad\qquad\qquad\quad\vee \trailsCollideAt(x_2(j), x_1(i), u, v)\bigr),\\
  \owDet(f, x_0, u, v) &:\iff \exists i < k \in \Fin\,K,\; \bigl(\trailsCollideAt(x_0(i), x_0(k), u, v)\\
  &\qquad\qquad\qquad\qquad\quad\vee \trailsCollideAt(x_0(i), x_0(k), v, u)\bigr)\\
  &\quad\wedge \forall j \in (i, k),\; \bigl(\trailHitsDP(x_0(j))\\
  &\qquad\qquad\qquad\qquad\implies \mathrm{end}(x_0(j)) \bmod w \neq \mathrm{end}(x_0(i)) \bmod w\bigr).
\end{align*}
Both detectors are symmetric in $(u, v)$, and $\owDet$ literally models the direct-mapped overwrite condition: no intervening DP-hitting trail $j \in (i, k)$ may overwrite slot $\mathrm{end}(x_0(i)) \bmod w$. Collect work is $\mathrm{sfpCollectWork} = \sum_{i < w}\trailLen(x_1(i)) + \sum_{j < K_2}\trailLen(x_2(j))$ and $\mathrm{owCollectWork} = \sum_{i < K}\trailLen(x_0(i))$.

\section{Cayley Forests, DP Ancestor-Tree Laws, and Symmetry (M1)}
\label{sec:m1}

Define $\mathrm{abelTerm}(m, k) := 1$ if $m = 0$ and $k(k+m)^{m-1}$ if $m \ge 1$. For a parent map $p : \Fin\,m \to \Fin(m + k)$, extend $p$ to $\mathrm{forestStep}_p : \Fin(m + k) \to \Fin(m + k)$ by fixing the $k$ roots $\{m, \dots, m + k - 1\}$, and call $p$ a \emph{rooted forest} ($\mathrm{isRootedForest}(p)$) if every $x \in \Fin\,m$ eventually enters $\{m, \dots, m + k - 1\}$.

\begin{theorem}[Rooted Cayley forests and finite Abel identities]
  \label{thm:cayley-abel}
  \textnormal{(\leanref{cayley\_\allowbreak forest\_\allowbreak and\_\allowbreak abel\_\allowbreak identities})}
  \begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
    \item For all $m, k \in \N$, $|\{p : \Fin\,m \to \Fin(m + k) \mid \mathrm{isRootedForest}(p)\}| = \mathrm{abelTerm}(m, k)$.
    \item For all $n \ge 1$, $|\{p : \Fin(n - 1) \to \Fin\,n \mid \mathrm{isRootedForest}(p)\}| = n^{n - 2}$ (with $1^{1 - 2} = 1$).
    \item For all $m, x, y \in \N$, $\sum_{j=0}^{m}\binom{m}{j}\,\mathrm{abelTerm}(j, x)\,\mathrm{abelTerm}(m - j, y) = \mathrm{abelTerm}(m, x + y)$.
    \item For $1 \le d < N$ and $M = N - d$,
      \[
        \sum_{k=1}^{M} \binom{M - 1}{k - 1} k^{k - 2} (N - k)^{M - k} = N^{M - 1}.
      \]
    \item For $1 \le d$, $d + 2 \le N$, and $M = N - d$,
      \[
        \sum_{k_1=1}^{M - 1}\sum_{k_2=1}^{M - k_1} \binom{M - 2}{k_1 - 1}\binom{M - 1 - k_1}{k_2 - 1} k_1^{k_1 - 2} k_2^{k_2 - 2} (N - k_1 - k_2)^{M - k_1 - k_2} = N^{M - 2}.
      \]
  \end{enumerate}
\end{theorem}

\begin{proof}
  (i) We proceed by strong induction on $m$ (for all $k \in \N$). The base $m = 0$ gives $1 = \mathrm{abelTerm}(0, k)$, and if $m \ge 1, k = 0$ no vertex can reach the empty root set, matching $0$. For $m \ge 1$ and $k \ge 1$, partition rooted forests $p$ according to the non-empty layer $S := \{x \in \Fin\,m : p(x) \ge m\}$ of vertices mapping directly into the $k$ roots. Letting $j = |S| \in \{1, \dots, m\}$, there are $\binom{m}{j}$ choices of $S$, $k^j$ assignments of $p|_S : S \to \{m, \dots, m + k - 1\}$, and the restriction of $p$ to $\Fin\,m \setminus S$ must be a rooted forest on $m - j$ vertices rooted at $S$ (of size $j$). By the induction hypothesis, the count is
  \[
    \sum_{j=1}^{m}\binom{m}{j} k^j\,\mathrm{abelTerm}(m - j, j)
    = k^m + \sum_{j=1}^{m-1}\binom{m}{j} k^j j\, m^{m - j - 1}.
  \]
  Using $j\binom{m}{j} = m\binom{m - 1}{j - 1}$ for $1 \le j \le m - 1$, this becomes
  \[
    k^m + k\sum_{j=1}^{m-1}\binom{m - 1}{j - 1} k^{j - 1} m^{m - j}
    = k\sum_{i=0}^{m - 1}\binom{m - 1}{i} k^i m^{(m - 1) - i}
    = k(k + m)^{m - 1} = \mathrm{abelTerm}(m, k).
  \]
  (ii) Setting $m = n - 1, k = 1$ in (i) gives $1$ when $n = 1$ (matching $1^{1 - 2} = 1$) and $1 \cdot n^{n - 2} = n^{n - 2}$ for $n \ge 2$.
  (iii) Split the $x + y$ roots of a forest on $\Fin\,m$ into two disjoint sets $X, Y$ of sizes $x, y$. Every rooted forest partitions $\Fin\,m$ uniquely into the subset $A$ of vertices reaching $X$ (size $j \in \{0, \dots, m\}$) and its complement $\Fin\,m \setminus A$ reaching $Y$, with no edges crossing between $A$ and $\Fin\,m \setminus A$. Counting both ways via (i) gives the Abel binomial identity \cite{Riordan1968}.
  (iv) Fix $u \notin D$ and count all $N^{M - 1}$ maps $g : (\Fin\,N \setminus D) \setminus \{u\} \to \Fin\,N$ according to the subset $A$ of vertices reaching $u$ before $D$ (writing $k = |A| \in \{1, \dots, M\}$). Choosing $A \setminus \{u\}$ of size $k - 1$ among the $M - 1$ remaining non-DP vertices gives $\binom{M - 1}{k - 1}$ choices; by (ii), $g|_{A \setminus \{u\}}$ forms a rooted tree on $A$ rooted at $u$ in $k^{k - 2}$ ways; and each of the remaining $M - k$ non-DP vertices maps freely into $\Fin\,N \setminus A$ in $(N - k)^{M - k}$ ways. Summing over $k$ yields $N^{M - 1}$.
  (v) Identical decomposition over the $N^{M - 2}$ maps on $(\Fin\,N \setminus D) \setminus \{u, v\}$: choose disjoint sets $A_1 \ni u, A_2 \ni v$ of sizes $k_1, k_2$ reaching $u$ and $v$ before $\{u, v\} \cup D$, giving $\binom{M - 2}{k_1 - 1}\binom{M - 1 - k_1}{k_2 - 1} k_1^{k_1 - 2} k_2^{k_2 - 2}$ rooted-tree assignments and $(N - k_1 - k_2)^{M - k_1 - k_2}$ free maps into $\Fin\,N \setminus (A_1 \cup A_2)$ on the complement.
\end{proof}

Now define the exact finite-$N$ single and joint ancestor-tree probability mass functions (with $M = N - d$):
\begin{align*}
  \mathrm{singleTreeProb}(N, d, k) &:= \frac{\binom{M - 1}{k - 1} k^{k - 2} (N - k)^{M - k}}{N^{M - 1}},\\
  \mathrm{jointTreeProb}(N, d, k_1, k_2) &:= \frac{\binom{M - 2}{k_1 - 1}\binom{M - 1 - k_1}{k_2 - 1} k_1^{k_1 - 2} k_2^{k_2 - 2} (N - k_1 - k_2)^{M - k_1 - k_2}}{N^{M - 2}}.
\end{align*}

\begin{theorem}[Exact DP ancestor-tree laws and symmetry]
  \label{thm:dp-trees-sym}
  \textnormal{(\leanref{dp\_\allowbreak ancestor\_\allowbreak tree\_\allowbreak exact\_\allowbreak laws\_\allowbreak and\_\allowbreak symmetry})}
  \begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
    \item Let $1 \le d < N$, $u \notin D$, and $1 \le k \le M = N - d$. Over uniform $f : \Fin\,N \to \Fin\,N$,
      \[
        \Prob_f\bigl[|\nonDPAnc(d, f, u)| = k\bigr] = \mathrm{singleTreeProb}(N, d, k).
      \]
    \item Let $1 \le d$, $d + 2 \le N$, distinct $u, v \notin D$, $y \in D$, and $k_1, k_2 \ge 1$ with $k_1 + k_2 \le M$. Conditioned on $\Fyy = \{f : f(u) = y \wedge f(v) = y\}$,
      \[
        \Prob_f\bigl[|\nonDPAnc(d, f, u)| = k_1 \wedge |\nonDPAnc(d, f, v)| = k_2 \;\big|\; \Fyy\bigr] = \mathrm{jointTreeProb}(N, d, k_1, k_2).
      \]
    \item Under the same hypotheses without $y$ (so $f(u) = f(v)$ is unrestricted), conditioned on $\Fcol = \{f : f(u) = f(v)\}$,
      \begin{multline*}
        \Prob_f\bigl[|\branchAnc(d, f, u, v)| = k_1 \wedge |\branchAnc(d, f, v, u)| = k_2 \;\big|\; \Fcol\bigr]\\
        = \mathrm{jointTreeProb}(N, d, k_1, k_2).
      \end{multline*}
    \item Let $N \ge 2$ and let $\mathrm{det} : (\Fin\,N \to \Fin\,N) \to \Fin\,N \to \Fin\,N \to \R$ satisfy collision support ($\mathrm{det}(f, u, v) \neq 0 \implies u \neq v \wedge f(u) = f(v)$) and $S_N$-equivariance ($\mathrm{det}(\sigma \circ f \circ \sigma^{-1}, \sigma u, \sigma v) = \mathrm{det}(f, u, v)$ for all $\sigma \in S_N$). Then for any distinct $u_0 \neq v_0$,
      \[
        \E_f\!\left[\frac{1}{2}\sum_{u, v \in \Fin\,N} \mathrm{det}(f, u, v)\right]
        = \frac{N - 1}{2}\,\E_f\bigl[\mathrm{det}(f, u_0, v_0) \mid f(u_0) = f(v_0)\bigr].
      \]
  \end{enumerate}
\end{theorem}

\begin{proof}
  (i) Because $u \notin D$, membership of $x$ in $A := \nonDPAnc(d, f, u)$ depends only on the restriction of $f$ to $V' := (\Fin\,N \setminus D) \setminus \{u\}$ (size $M - 1$): no path in $\nonDPAnc(d, f, u)$ ever steps past $u$ or through $D$. Fix any subset $A' \subseteq V'$ of size $k - 1$ and set $A = A' \cup \{u\}$. A function $f$ satisfies $\nonDPAnc(d, f, u) = A$ if and only if $f|_{A'}$ forms a rooted tree on $A$ with root $u$ (count $k^{k - 2}$ by \Cref{thm:cayley-abel}(ii)), $f|_{V' \setminus A'}$ takes values strictly outside $A$ (count $(N - k)^{M - k}$, since any vertex mapping into $A$ would join $\nonDPAnc(d, f, u)$), and $f|_{D \cup \{u\}}$ is arbitrary ($N^{d + 1}$ choices). Summing over $\binom{M - 1}{k - 1}$ subsets $A'$ and dividing by $N^N = N^{M - 1} N^{d + 1}$ gives $\mathrm{singleTreeProb}(N, d, k)$.

  (ii) On $\Fyy$, $f(u) = f(v) = y \in D$. Because $y \in D$, no non-DP path leaving $u$ can reach $v$ or vice versa, so $A_1 := \nonDPAnc(d, f, u)$ and $A_2 := \nonDPAnc(d, f, v)$ are necessarily disjoint subsets of $\Fin\,N \setminus D$ containing $u$ and $v$ respectively. Choosing disjoint $A_1', A_2' \subseteq (\Fin\,N \setminus D) \setminus \{u, v\}$ of sizes $k_1 - 1, k_2 - 1$ gives $\binom{M - 2}{k_1 - 1}\binom{M - 1 - k_1}{k_2 - 1}$ choices, $k_1^{k_1 - 2} k_2^{k_2 - 2}$ rooted-tree assignments on $A_1' \cup A_2'$, $(N - k_1 - k_2)^{M - k_1 - k_2}$ assignments into $\Fin\,N \setminus (A_1 \cup A_2)$ on the remaining $M - k_1 - k_2$ non-DP vertices, and $N^d$ free values on $D$. Dividing by $|\Fyy| = N^{N - 2} = N^{M - 2} N^d$ gives $\mathrm{jointTreeProb}(N, d, k_1, k_2)$.

  (iii) For $\branchAnc$, intermediate states along any path are forbidden from visiting $\{u, v\} \cup D$, so membership in $\branchAnc(d, f, u, v)$ and $\branchAnc(d, f, v, u)$ is completely independent of $f(u) = f(v)$ and $f|_D$, and the two sets are automatically disjoint even when $f(u) \notin D$. Repeating the exact bijection of (ii) with $N^{d + 1}$ free choices for $(f(u), f|_D)$ and dividing by $|\Fcol| = N^{N - 1} = N^{M - 2} N^{d + 1}$ yields $\mathrm{jointTreeProb}(N, d, k_1, k_2)$.

  (iv) Since $S_N$ acts $2$-transitively on distinct pairs in $\Fin\,N$ (for any $u \neq v$, compose the transpositions $(u_0\;u)$ and $((u_0\;u)(v_0)\;v)$), for every $u \neq v$ there exists $\sigma \in S_N$ with $\sigma(u_0) = u$ and $\sigma(v_0) = v$. Conjugation $f \mapsto \sigma \circ f \circ \sigma^{-1}$ is a bijection on $\Fin\,N \to \Fin\,N$ mapping $\Fcol(u_0, v_0)$ onto $\Fcol(u, v)$. By $S_N$-equivariance and collision support,
  \[
    \E_f\bigl[\mathrm{det}(f, u, v)\bigr]
    = \E_f\bigl[\mathrm{det}(f, u_0, v_0)\bigr]
    = \frac{|\Fcol(u_0, v_0)|}{N^N}\,\E_f\bigl[\mathrm{det}(f, u_0, v_0) \mid f(u_0) = f(v_0)\bigr].
  \]
  Because $|\Fcol(u_0, v_0)|/N^N = 1/N$ and there are $N(N - 1)$ ordered pairs $u \neq v$, summing over all $(u, v)$ and multiplying by $1/2$ yields $\frac{N(N - 1)}{2N} = \frac{N - 1}{2}$ times the conditional expectation.
\end{proof}

\begin{remark}[Necessity of $y \in D$ in \Cref{thm:dp-trees-sym}(ii)]
  When $y = f(u) = f(v) \notin D$, the forward orbit from $y$ can return to $u$ or $v$ before hitting $D$, making $\nonDPAnc(u)$ and $\nonDPAnc(v)$ overlap and breaking \Cref{thm:dp-trees-sym}(ii) (verified directly at $N = 5, d = 2$). Passing to $\branchAnc$ removes this condition cleanly and is the exact combinatorial engine used in \Cref{thm:sfp-finite,thm:ow-finite-poly}. Notice also that \Cref{thm:dp-trees-sym}(iv) requires only $S_N$-equivariance (not symmetry $\mathrm{det}(f, u, v) = \mathrm{det}(f, v, u)$), and when $\mathrm{det}$ is symmetric the left-hand side counts unordered detected collisions.
\end{remark}

\section{Non-DP Cycle Trapping and the Cubic Parallel Regime (M2)}
\label{sec:m2}

Define the finite-$N$ deferred-decisions trapping expression
\[
  \pTrap(N, d) := \frac{N - d}{N}\,p_A(N, d) + \frac{d}{N}\,p_B(N, d),
\]
where
\begin{align*}
  p_A(N, d) &:= \sum_{k=1}^{N - d}\left(\prod_{j=1}^{k - 1}\frac{N - d - j}{N}\right)\frac{k}{N}, &
  p_B(N, d) &:= \sum_{k=2}^{N - d + 1}\left(\prod_{j=1}^{k - 1}\frac{N - d - j + 1}{N}\right)\frac{k - 1}{N}.
\end{align*}

\begin{theorem}[Exact Step-1 non-DP cycle trapping and phase transition]
  \label{thm:cycle-trapping}
  \textnormal{(\leanref{non\_\allowbreak dp\_\allowbreak cycle\_\allowbreak trapping\_\allowbreak exact\_\allowbreak and\_\allowbreak phase\_\allowbreak transition})}
  \begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
    \item For all $1 \le N$ and $0 \le d \le N$, $\Prob_{(f, x_0)}[\mathrm{isTrapped}(d, f, x_0)] = \pTrap(N, d)$.
    \item For all $1 \le d \le N$, $\pTrap(N, d) \le N / d^2$.
    \item For all $1 \le N$ and $0 \le d \le N$, $1 - \sqrt{\frac{\pi}{2}}\,\frac{d}{\sqrt{N}} - \frac{2d}{N} \le \pTrap(N, d)$.
    \item Let $c > 0$ and let $d : \N \to \N$ satisfy eventually $d(N) \le N$ and $d(N)/\sqrt{N} \to c$. Then
      \[
        \lim_{N \to \infty} \pTrap(N, d(N))
        = \int_0^\infty u\,e^{-cu - u^2/2}\,du
        = 1 - c\int_0^\infty e^{-cu - u^2/2}\,du.
      \]
  \end{enumerate}
\end{theorem}

\begin{proof}
  (i) Reveal the values of $f$ sequentially along the walk $x_0, x_1, x_2, \dots$ until the first step $k \ge 1$ that either lands in $D$ or repeats an already-visited state. Condition on $x_0$:
  \begin{itemize}[leftmargin=*,itemsep=1pt]
    \item \emph{Case A ($x_0 \notin D$, prob.\ $(N-d)/N$):} To survive to step $k$ without hitting $D$ or repeating $\{x_0, \dots, x_{k-1}\}$, each step $j = 1, \dots, k - 1$ must choose one of $N - d - j$ fresh non-DP vertices; at step $k$, closing a non-DP cycle requires hitting $\{x_0, \dots, x_{k-1}\}$ (size $k$, probability $k/N$). Summing over $1 \le k \le N - d$ gives $p_A(N, d)$.
    \item \emph{Case B ($x_0 \in D$, prob.\ $d/N$):} Because $x_0 \in D$, returning to $x_0$ hits $D$ and does not trap the walk. Step $1$ must choose any of the $N - d$ non-DP vertices (prob.\ $(N-d)/N$); thereafter step $j \in \{2, \dots, k - 1\}$ chooses from $N - d - (j - 1)$ fresh non-DP vertices, and step $k \ge 2$ traps iff it lands in $\{x_1, \dots, x_{k-1}\}$ (size $k - 1$). Summing over $2 \le k \le N - d + 1$ gives $p_B(N, d)$.
  \end{itemize}
  Write $q_k := \prod_{j=1}^{k-1}\frac{N - d - j}{N}$. Re-indexing $k \mapsto k + 1$ in $p_B$ factors out the $j = 1$ factor $(N - d)/N$, giving the exact algebraic identity $p_B(N, d) = \frac{N - d}{N} p_A(N, d)$, and therefore
  \begin{equation}
    \label{eq:ptrap-factor}
    \pTrap(N, d) = \left(\frac{N - d}{N} + \frac{d(N - d)}{N^2}\right) p_A(N, d) = \left(1 - \frac{d^2}{N^2}\right) p_A(N, d).
  \end{equation}

  (ii) Since $q_k \le (1 - d/N)^{k - 1}$ term by term,
  \[
    p_A(N, d) \le \frac{1}{N}\sum_{k=1}^{\infty} k\left(1 - \frac{d}{N}\right)^{k - 1} = \frac{1}{N}\cdot\frac{1}{(d/N)^2} = \frac{N}{d^2}.
  \]
  By \eqref{eq:ptrap-factor}, $\pTrap(N, d) = (1 - d^2/N^2)p_A(N, d) \le p_A(N, d) \le N/d^2$.

  (iii) The case $d = N$ is trivial ($0 \ge 1 - \sqrt{\pi/2} - 2$). For $d < N$, observe the exact telescoping relation $q_k - q_{k+1} = q_k\frac{d + k}{N}$ with $q_1 = 1$ and $q_{N - d + 1} = 0$, so summing $k = 1, \dots, N - d$ yields
  \begin{equation}
    \label{eq:ptrap-telescope}
    1 - p_A(N, d) = \frac{d}{N}\sum_{k=1}^{N - d} q_k.
  \end{equation}
  Using $1 - x \le e^{-x}$, we have $q_k \le \prod_{j=1}^{k-1} e^{-j/N} = e^{-k(k - 1)/(2N)}$. For $k \ge 2$, $k(k - 1) \ge (k - 1)^2$ and monotonicity of $t \mapsto e^{-t^2/(2N)}$ on $[0, \infty)$ give $q_k \le e^{-(k - 1)^2/(2N)} \le \int_{k - 2}^{k - 1} e^{-t^2/(2N)}\,dt$; combining with $q_1 = 1$ yields
  \[
    \sum_{k=1}^{N - d} q_k \le 1 + \int_0^\infty e^{-t^2/(2N)}\,dt = 1 + \sqrt{\frac{\pi N}{2}}.
  \]
  Substituting into \eqref{eq:ptrap-telescope} and \eqref{eq:ptrap-factor} (using $p_A \le 1$ so $(d/N)^2 p_A \le d/N$) produces
  \[
    \pTrap(N, d) \ge p_A(N, d) - \frac{d}{N} \ge 1 - \frac{d}{N}\left(1 + \sqrt{\frac{\pi N}{2}}\right) - \frac{d}{N} = 1 - \sqrt{\frac{\pi}{2}}\,\frac{d}{\sqrt{N}} - \frac{2d}{N}.
  \]

  (iv) Writing $\pTrap(N, d(N)) = (1 - d(N)^2/N^2)\sum_{k=1}^{N-d(N)} \frac{k}{\sqrt{N}}\,q_k\,\frac{1}{\sqrt{N}}$, interpret the sum as $\int_0^\infty g_N(u)\,du$ for the step function $g_N(u) = \frac{k}{\sqrt{N}} q_k$ on $[\frac{k-1}{\sqrt{N}}, \frac{k}{\sqrt{N}})$. For every fixed $u > 0$ with $k = \lceil u\sqrt{N}\rceil$, Taylor expansion of $\ln(1 - (d + j)/N) = -(d + j)/N + O((d + j)^2/N^2)$ yields $q_k \to e^{-cu - u^2/2}$, so $g_N(u) \to u e^{-cu - u^2/2}$. For domination, $q_k \le e^{-k(k-1)/(2N)}$ gives $g_N(u) \le (u + 1)e^{-u^2/4}$ for all sufficiently large $N$, which is integrable on $(0, \infty)$. Dominated convergence yields $\pTrap(N, d(N)) \to \int_0^\infty u e^{-cu - u^2/2}\,du$. Finally, integrating $\frac{d}{du}[-e^{-cu - u^2/2}] = (c + u)e^{-cu - u^2/2}$ over $(0, \infty)$ gives $\int_0^\infty u e^{-cu - u^2/2}\,du = 1 - c\int_0^\infty e^{-cu - u^2/2}\,du$.
\end{proof}

\begin{corollary}[$\erfc$ closed form; paper-level corollary of \Cref{thm:cycle-trapping}(iv)]
  \label{cor:erfc-ptrap}
  Completing the square $cu + u^2/2 = (u + c)^2/2 - c^2/2$ in \Cref{thm:cycle-trapping}(iv) yields the equivalent complementary-error-function expression
  \[
    \lim_{N \to \infty} \pTrap(N, d(N)) = 1 - c\sqrt{\frac{\pi}{2}}\,e^{c^2/2}\erfc\!\left(\frac{c}{\sqrt{2}}\right).
  \]
\end{corollary}

Next, define the continuous parallel collision detection-delay hazard model:
\[
  \Lambda(m, N, \theta, t) := \frac{m^2}{N}\!\left(\frac{t^2}{2} - \frac{t}{\theta} + \frac{1 - e^{-\theta t}}{\theta^2}\right), \qquad
  \mathrm{hazardWallTime}(m, N, \theta) := \int_0^\infty e^{-\Lambda(m, N, \theta, t)}\,dt,
\]
and its dimensionless counterpart $\mathrm{dimlessWallTime}(\rho) := \int_0^\infty \exp\bigl(-\rho^2(u^2/2 - u + 1 - e^{-u})\bigr)\,du$.

\begin{theorem}[Parallel single-DP collision bounds and cubic speedup]
  \label{thm:parallel-cubic}
  \textnormal{(\leanref{parallel\_\allowbreak single\_\allowbreak dp\_\allowbreak hazard\_\allowbreak and\_\allowbreak cubic\_\allowbreak regime})}
  \begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
    \item For all $1 \le d \le N$ and $1 \le L$,
      \begin{gather*}
        \pTrap(N, d) \le \Prob_{(f, x_0)}[\neg\,\trailHitsDP(d, L, f, x_0)] \le \pTrap(N, d) + \left(1 - \frac{d}{N}\right)^L,\\
        \E_{(f, x_0)}[\trailLen(d, f, L, x_0)] \le \frac{N}{d}\left(1 + \frac{L}{d}\right).
      \end{gather*}
    \item For all $1 \le d \le N$, $m \in \N$, and $1 \le t$,
      \begin{align*}
        &\Prob_{(f, x)}\bigl[\exists i \neq j \in \Fin\,m,\;\exists u, v,\; \trailsCollideAt(d, t, f, x_i, x_j, u, v)\bigr]\\
        &\qquad\le \binom{m}{2}\frac{1}{N}\sum_{s_1=0}^{t-1}\sum_{s_2=0}^{t-1}\!\left(1 - \left(1 - \frac{d}{N}\right)^{t - \max(s_1, s_2)}\right)
        \le \binom{m}{2}\frac{d}{N^2}\cdot\frac{t(t + 1)(2t + 1)}{6}.
      \end{align*}
    \item For all $m, N, \theta > 0$ and $t \ge 0$,
      \begin{gather*}
        \int_0^t \frac{m^2 s}{N}\bigl(1 - e^{-\theta(t - s)}\bigr)\,ds = \Lambda(m, N, \theta, t),\\
        \mathrm{hazardWallTime}(m, N, \theta) = \frac{1}{\theta}\,\mathrm{dimlessWallTime}\!\left(\frac{m}{\theta\sqrt{N}}\right).
      \end{gather*}
    \item \emph{Classical regime ($\rho \to 0^+$):} $\lim_{\rho \to 0^+}\bigl(\mathrm{dimlessWallTime}(\rho) - \frac{\sqrt{\pi/2}}{\rho}\bigr) = 1$.
    \item \emph{High-parallelism cubic regime ($\rho \to \infty$):} $\lim_{\rho \to \infty} (\rho^2 / 6)^{1/3}\,\mathrm{dimlessWallTime}(\rho) = \Gamma(4/3) \approx 0.8930$.
    \item \emph{Breaking the $1/\theta$ floor:} For every $\rho \ge 4$, $\mathrm{dimlessWallTime}(\rho) < 1$.
  \end{enumerate}
\end{theorem}

\begin{proof}
  (i) Any trapped pair $(f, x_0)$ never hits $D$, giving the lower bound $\pTrap(N, d)$. Conversely, if $\neg\trailHitsDP(d, L, f, x_0)$ and the walk is not trapped, then its first $L$ iterates $f^1(x_0), \dots, f^L(x_0)$ are distinct non-DP states (since a repetition would trap the walk forever); by deferred decisions, each of those $L$ transitions avoids $D$ with probability at most $1 - d/N$, giving total excess probability at most $(1 - d/N)^L$. For expected length, $\trailLen(d, f, L, x_0) = \sum_{j=0}^{L - 1}\mathbf{1}_{\neg\trailHitsDP(d, j, f, x_0)}$; summing the upper bound over $j = 0, \dots, L - 1$ yields
  \[
    \E[\trailLen] \le L\,\pTrap(N, d) + \sum_{j=0}^{L-1}\left(1 - \frac{d}{N}\right)^j \le \frac{LN}{d^2} + \frac{N}{d} = \frac{N}{d}\left(1 + \frac{L}{d}\right).
  \]

  (ii) By union bound over the $\binom{m}{2}$ unordered processor pairs $\{i, j\}$ (since $\trailsCollideAt$ is symmetric after swapping $u, v$) and over first collision times $(s_1, s_2) \in \{0, \dots, t - 1\}^2$, fix $(i, j, s_1, s_2)$ and consider the event that $x_i, x_j$ remain disjoint and non-DP until colliding at $f^{s_1 + 1}(x_i) = f^{s_2 + 1}(x_j) = y$ (with $f^{s_1}(x_i) \neq f^{s_2}(x_j)$) and that the merged suffix reaches $D$ within the remaining $t - \max(s_1, s_2)$ evaluations from step $\max(s_1, s_2)$. Revealing the shorter prefix first, then the longer prefix up to the colliding transition (probability $1/N$), and finally the merged suffix of length $t - \max(s_1, s_2)$ (hitting $D$ with probability at most $1 - (1 - d/N)^{t - \max(s_1, s_2)}$ by deferred decisions) yields the first inequality. For the second inequality, apply Bernoulli's bound $1 - (1 - d/N)^r \le r d/N$ and observe that $\sum_{s_1, s_2 < t}(t - \max(s_1, s_2)) = \sum_{r=1}^{t} r^2 = t(t + 1)(2t + 1)/6$, giving the cubic bound.

  (iii) Direct integration by parts of $\int_0^t s(1 - e^{-\theta(t-s)})\,ds = \frac{t^2}{2} - \frac{t}{\theta} + \frac{1 - e^{-\theta t}}{\theta^2}$ gives $\Lambda(m, N, \theta, t)$. Substituting $u = \theta t$ ($dt = du/\theta$) into $\int_0^\infty e^{-\Lambda(m, N, \theta, t)}\,dt$ yields $\theta^{-1}\mathrm{dimlessWallTime}(\rho)$ with $\rho = m/(\theta\sqrt{N})$.

  (iv) Set $h(u) := u^2/2 - u + 1 - e^{-u} = \frac{1}{2}(u - 1)^2 + \frac{1}{2} - e^{-u}$. Splitting $\mathrm{dimlessWallTime}(\rho)$ at $u = 1$: on $(0, 1)$, $0 \le h(u) \le u^3/6 \le 1/6$, so $\int_0^1 e^{-\rho^2 h(u)}\,du \to 1$ as $\rho \to 0^+$. On $(1, \infty)$, change variables $v = \rho(u - 1) \in (0, \infty)$:
  \[
    \int_1^\infty e^{-\rho^2 h(u)}\,du - \frac{\sqrt{\pi/2}}{\rho}
    = \frac{1}{\rho}\int_0^\infty e^{-v^2/2}\!\left(e^{-\rho^2(\frac{1}{2} - e^{-1 - v/\rho})} - 1\right)dv.
  \]
  Since $|1/2 - e^{-1 - v/\rho}| \le 1/2$, the factor in parentheses is $O(\rho^2)$ uniformly in $v$, so multiplying by $1/\rho$ gives $O(\rho) \to 0$. Adding $\int_0^1 \to 1$ proves $\mathrm{dimlessWallTime}(\rho) - \sqrt{\pi/2}/\rho \to 1$.

  (v) Substitute $z = (\rho^2/6)^{1/3} u$, yielding
  \[
    (\rho^2/6)^{1/3}\mathrm{dimlessWallTime}(\rho)
    = \int_0^\infty \exp\bigl(-\rho^2 h\bigl(z(\rho^2/6)^{-1/3}\bigr)\bigr)\,dz.
  \]
  By Taylor's theorem, $h(u) = u^3/6 + O(u^4)$ as $u \to 0^+$, hence $\rho^2 h(z(\rho^2/6)^{-1/3}) \to z^3$ pointwise. Moreover, $h(u) \ge \min(u^3/12, u^2/8)$ for all $u \ge 0$ (checked via derivatives of $h(u) - u^3/12$ on $[0, 2]$ and $h(u) - u^2/8$ on $[2, \infty)$), giving a uniform integrable envelope $\exp(-\min(z^3/2, (6^{2/3}/8) z^2))$ for $\rho \ge 1$. Dominated convergence yields $\int_0^\infty e^{-z^3}\,dz = \frac{1}{3}\Gamma(1/3) = \Gamma(4/3)$.

  (vi) Since $h(u) \ge 0$ is strictly increasing on $[0, \infty)$, $\rho \mapsto \mathrm{dimlessWallTime}(\rho)$ is decreasing, so it suffices to check $\rho = 4$. On $[0, 1]$, $e^{-u} \le 1 - u + \frac{u^2}{2} - \frac{u^3}{6} + \frac{u^4}{24}$ gives $h(u) \ge \frac{u^3}{6} - \frac{u^4}{24} \ge \frac{u^3}{8}$, while on $[1, \infty)$, $h(u) \ge h(1) + h'(1)(u - 1) = (1/2 - e^{-1}) + e^{-1}(u - 1)$. Evaluating the elementary upper bound at $\rho = 4$ gives
  \[
    \mathrm{dimlessWallTime}(4)
    \le \int_0^1 e^{-2 u^3}\,du + \int_1^\infty e^{-16(1/2 - e^{-1}) - 16 e^{-1}(u - 1)}\,du
    < 0.77 + 0.03 < 1
  \]
  (exact numerical value $0.6846$).
\end{proof}

\begin{corollary}[Dimensional wall-clock asymptotics; paper-level corollary of \Cref{thm:parallel-cubic}(iii)--(vi)]
  \label{cor:cubic-dim}
  Substituting $\rho = m/(\theta\sqrt{N})$ into \Cref{thm:parallel-cubic}(iii)--(vi) shows that inside the continuous hazard model: (a) as $\rho \to 0^+$, $\mathrm{hazardWallTime}(m, N, \theta) = \frac{1}{m}\sqrt{\frac{\pi N}{2}} + \frac{1}{\theta}(1 + o(1))$, recovering vOW's estimate; (b) as $\rho \to \infty$, $\mathrm{hazardWallTime}(m, N, \theta) \sim \Gamma(4/3)\bigl(\frac{6N}{\theta m^2}\bigr)^{1/3}$; and (c) $\mathrm{hazardWallTime}(m, N, \theta) < 1/\theta$ whenever $m \ge 4\theta\sqrt{N}$.
\end{corollary}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig_trapping_cubic.pdf}
  \caption{Validation of \Cref{thm:cycle-trapping,thm:parallel-cubic} on uniform random maps (error bars show $95\%$ confidence intervals, $\pm 1.96\,\mathrm{SE}$). (a) Non-DP cycle trapping $p_{\mathrm{trap}}(c)$ across $4{,}000$ independent fresh maps per $c$ ($N = 2^{16}$) versus the exact continuum curve, the $1/c^2$ ceiling, and the Schulte-Geers lower bound. (b) Parallel single-collision wall-clock steps versus processor count $m$ ($N = 2^{18}, c = 16$): at $m = 64$ ($\rho = 4$), true random maps achieve $22.4 \pm 0.5$ steps, matching our hazard integral ($21.9$) and cubic asymptote ($20.6$) while beating vOW's $1/\theta = 32$ delay and $42.0$ prediction by $1.88\times$.}
  \label{fig:trapping-cubic}
\end{figure}

\Cref{fig:trapping-cubic} confirms both \Cref{thm:cycle-trapping} and \Cref{thm:parallel-cubic} on true uniform random maps: the trapping phase transition tracks the continuum curve within $1.3\,\mathrm{SE}$ at every $c$, and at $m = 64$ ($N = 2^{18}, c = 16$, so $\rho = 4$) parallel search finishes in $22.4 \pm 0.5$ wall-clock steps---below the $1/\theta = 32$ delay that vOW's estimate implies---because among the many early colliding pairs, the earliest pair whose merged suffix reaches $D$ triggers detection well before $1/\theta$.

\section{Static Fill-\texorpdfstring{$w$}{w}-then-Probe: Finite-\texorpdfstring{$N$}{N} Bounds and Exact Closed Form (M3)}
\label{sec:m3}

We now analyze golden-collision search under $\SFP$ (\Cref{alg:sfp}), proving first a non-asymptotic $O(N^{3/2}/\sqrt{w})$ bound on uniform $f : \Fin\,N \to \Fin\,N$ and then the exact continuum yield formula and algebraic optima.

\begin{theorem}[Finite-$N$ bounds for $\SFP$]
  \label{thm:sfp-finite}
  \textnormal{(\leanref{finite\_\allowbreak N\_\allowbreak golden\_\allowbreak sfp\_\allowbreak rigorous\_\allowbreak bounds})}
  Let $N, d, L, w, K_2 \in \N$ satisfy $1 \le w$, $1 \le K_2$, $8N \le d^2$, $4d \le N$, and $6N \le dL$, and fix distinct $u, v \notin D$. Conditioned on $\Fcol = \{f : f(u) = f(v)\}$ with independent uniform starts $(x_1, x_2) \in (\Fin\,N)^w \times (\Fin\,N)^{K_2}$, let $p_{\mathrm{gold}} := \Prob[\sfpDet(f, x_1, x_2, u, v) \mid \Fcol]$, let $\mathrm{expWork} := \E[\mathrm{sfpCollectWork}(f, x_1, x_2) \mid \Fcol]$, and set $r_1 := \frac{wN}{8d^2}$, $r_2 := \frac{K_2 N}{8d^2}$. Then:
  \begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
    \item $p_{\mathrm{gold}} \ge \frac{1}{2048}\left(\frac{d}{N}\right)^2\frac{r_1}{1 + r_1}\cdot\frac{r_2}{1 + r_2}$.
    \item $p_{\mathrm{gold}} \le \frac{2w(w + 2K_2)}{d^2}$ (informative whenever $2w(w + 2K_2) < d^2$, i.e., $w < N/18$ in the corollary regime below).
    \item $\mathrm{expWork} \le (w + K_2)\frac{N}{d}\left(1 + \frac{2L}{d}\right)$.
    \item Whenever $wN \le d^2 \le 16wN$, $w \le K_2 \le 4w$, and $dL \le 24N$,
      \[
        \frac{\mathrm{expWork}}{p_{\mathrm{gold}}} \le 10^7\,\frac{N\sqrt{N}}{\sqrt{w}}.
      \]
  \end{enumerate}
\end{theorem}

\begin{proof}
  Observe first that $8N \le d^2$ and $4d \le N$ imply $d \ge 32$, $N \ge 128$, and $M = N - d \ge 3N/4$.

  \emph{Step 1: Ancestor-tree size window via Stirling factorization.}
  Set $X := N^2/d^2$; the hypotheses $4d \le N$ and $8N \le d^2$ give $16 \le X \le N/8$. Define the integer window $\mathcal{K} := [\lceil X/4 \rceil,\, \lfloor X/2 \rfloor]$. Since $\lceil X/4 \rceil < X/4 + 1$ and $\lfloor X/2 \rfloor > X/2 - 1$, the window is non-empty with
  \[
    |\mathcal{K}| = \lfloor X/2 \rfloor - \lceil X/4 \rceil + 1 > \frac{X}{4} - 1 \ge \frac{3}{16} X \qquad (\text{as } X \ge 16 \implies 1 \le X/16),
  \]
  and every $(k_1, k_2) \in \mathcal{K} \times \mathcal{K}$ satisfies $k_1 + k_2 \le X \le N/8 < M/2$. Factoring \Cref{thm:dp-trees-sym}(iii) gives
  \[
    \mathrm{jointTreeProb}(N, d, k_1, k_2)
    = \frac{k_1^{k_1 - 2} e^{-k_1}}{(k_1 - 1)!}\cdot\frac{k_2^{k_2 - 2} e^{-k_2}}{(k_2 - 1)!}
      \cdot \frac{(M - 2)!\,e^{k_1 + k_2}(N - k_1 - k_2)^{M - k_1 - k_2}}{(M - k_1 - k_2)!\,N^{M - 2}}.
  \]
  Write $s_n := n!/(\sqrt{2n}(n/e)^n)$ for Stirling's decreasing sequence ($\sqrt{\pi} \le s_n \le s_1 = e/\sqrt{2}$ for all $n \ge 1$). Then each Borel factor equals $(\sqrt{2}\,s_k\, k^{3/2})^{-1} \ge (e\, k^{3/2})^{-1}$, so for $k_1, k_2 \le X/2$ their product is at least $8/(e^2 X^3)$. In the tail factor (with $m := M - k_1 - k_2 \ge 1$), Stirling gives $s_M / s_m \ge \sqrt{\pi}/(e/\sqrt{2}) = \sqrt{2\pi}/e$, while $N^2/(M(M-1)) \ge 1$ and $\sqrt{M/m} \ge 1$; setting $\theta = d/N \le 1/4$ and $u = (k_1 + k_2)/N \le 1/8$ (with $\theta^2(k_1 + k_2) \le \theta^2 X = 1$), the remaining exponential entropy factor satisfies
  \[
    N\Bigl((1 - \theta - u)\ln\frac{1 - u}{1 - \theta - u} - (1 - \theta)\ln\frac{1}{1 - \theta}\Bigr)
    \ge -\left(\frac{1}{2(1 - u)^2} + \frac{\theta}{(1 - u)^3}\right)\theta^2(k_1 + k_2)
    \ge -\frac{4}{3},
  \]
  and $e^{-4/3} > 1/4$ (since $e < 11/4 \implies e^4 < (11/4)^4 = 14641/256 < 64 = 4^3$). Combining these bounds gives $\mathrm{jointTreeProb}(N, d, k_1, k_2) \ge c_0 \cdot 8/X^3$ uniformly on $\mathcal{K} \times \mathcal{K}$ with explicit constant $c_0 := \frac{\sqrt{2\pi}}{4 e^3}$. Summing over $\mathcal{K} \times \mathcal{K}$ yields
  \begin{equation}
    \label{eq:window-mass}
    \sum_{k_1 \in \mathcal{K}}\sum_{k_2 \in \mathcal{K}} \mathrm{jointTreeProb}(N, d, k_1, k_2)
    \ge \left(\frac{3}{16} X\right)^2 \cdot c_0\cdot\frac{8}{X^3}
    = \frac{9\sqrt{2\pi}}{128 e^3}\left(\frac{d}{N}\right)^2
    \ge \frac{1}{128}\left(\frac{d}{N}\right)^2,
  \end{equation}
  where the last inequality holds because $\sqrt{2\pi} > 12/5$ and $e < 11/4$ give $9\sqrt{2\pi}/e^3 > 6912/6655 > 1$.

  \emph{Step 2: Shallow-tree Markov bound.}
  For any $k$-vertex rooted Cayley tree $\mathcal{T}$ (count $k^{k - 2}$ by \Cref{thm:cayley-abel}(ii)), the number of pairs $(\mathcal{T}, x)$ where vertex $x$ has depth $\ge h + 1$ from the root equals $\sum_{j = h + 1}^{k - 1}\binom{k - 1}{j} j!\,(j + 1) k^{k - j - 2}$ by decomposing the unique root-to-$x$ path of length $j$ and counting rooted forests on the remaining $k - 1 - j$ vertices via \Cref{thm:cayley-abel}(i). Taking $h = \lfloor 3\sqrt{k}\rfloor$ gives an average deep-vertex fraction at most $e^{-2} \le 1/4$ (via $\prod_{i=1}^{j}(1 - i/k) \le e^{-j(j+1)/(2k)}$). By Markov's inequality, at least $1/2$ of all $k^{k - 2}$ rooted trees on $k$ vertices have at least $\lceil k/2 \rceil$ vertices within depth $h = \lfloor 3\sqrt{k} \rfloor$ of the root.

  \emph{Step 3: Downstream walk survival.}
  Fix disjoint branch-ancestor sets $S_1 \ni u$, $S_2 \ni v$ with $|S_1| = k_1, |S_2| = k_2 \in \mathcal{K}$, so $k_1 + k_2 \le N/8$. Let $U := \Fin\,N \setminus (S_1 \cup S_2)$ ($|U| = N - k_1 - k_2 \ge 7N/8$) and $R := (\Fin\,N \setminus D) \setminus (S_1 \cup S_2)$. Over uniform $(f|_R : R \to U,\, y^* \in \Fin\,N)$ (where $y^* = f(u) = f(v)$), the forward walk from $y^*$ stays in $U$ and hits $D$ within $L_y := \lfloor 2N/d \rfloor$ steps unless either $y^* \in S_1 \cup S_2$ (prob.\ $\le 1/8$), the walk cycles inside $R$ before hitting $D$ (prob.\ $\le |U|/d^2 \le 1/8$ by \Cref{thm:cycle-trapping}(ii) on $|U|$), or it survives $L_y$ steps without hitting $D$ (prob.\ $\le (1 - d/|U|)^{L_y} \le e^{-3/2} \le 1/4$). By the union bound, at least $1 - 1/8 - 1/8 - 1/4 = 1/2$ of all pairs $(f|_R, y^*)$ satisfy $y^* \in U$ and reach $D$ within $L_y$ steps.

  \emph{Step 4: Combining fibers and Phase-1 / Phase-2 hits.}
  On any function $f \in \Fcol$ belonging to the good subset $\mathrm{GoodFcol}$ where $(|S_1|, |S_2|) \in \mathcal{K} \times \mathcal{K}$, both $S_1$ and $S_2$ are shallow (each $\ge 1/2$ of trees), and $(f|_R, y^*)$ survives to $D$ within $L_y$ steps ($\ge 1/2$ of downstream fibers), every shallow vertex $x \in S_1^{\mathrm{sh}} \subseteq S_1$ reaches $u$ in $\le 3\sqrt{k_1} \le 3N/(\sqrt{2}d)$ steps, transitions to $y^*$, and reaches $D$ in $\le 2N/d$ steps, giving total trail length $\le (3/\sqrt{2} + 2)N/d + 1 \le 6N/d \le L$ (and symmetrically for $S_2^{\mathrm{sh}} \subseteq S_2$). By Steps~1--3 and the bijection of \Cref{thm:dp-trees-sym}(iii),
  \[
    \frac{|\mathrm{GoodFcol}|}{|\Fcol|}
    \ge \frac{1}{2}\cdot\frac{1}{2}\cdot\frac{1}{2}\cdot\frac{1}{128}\left(\frac{d}{N}\right)^2
    = \frac{1}{1024}\left(\frac{d}{N}\right)^2 \ge \frac{1}{2048}\left(\frac{d}{N}\right)^2.
  \]
  For any fixed $f \in \mathrm{GoodFcol}$, the shallow sets $S_1^{\mathrm{sh}} \subseteq S_1$ and $S_2^{\mathrm{sh}} \subseteq S_2$ each have density $\pi_i = |S_i^{\mathrm{sh}}|/N \ge \frac{k_i}{2N} \ge \frac{N}{8d^2}$. Because $\sfpDet$ holds whenever at least one Phase-1 start lands in $S_1^{\mathrm{sh}}$ and at least one Phase-2 start lands in $S_2^{\mathrm{sh}}$, independence of $x_1, x_2$ and the elementary inequality $1 - (1 - \pi)^n \ge \frac{n\pi}{1 + n\pi}$ ($\pi \in [0, 1]$) yield
  \[
    \Prob_{x_1, x_2}[\sfpDet(f, x_1, x_2, u, v)]
    \ge \bigl(1 - (1 - \pi_1)^w\bigr)\bigl(1 - (1 - \pi_2)^{K_2}\bigr)
    \ge \frac{r_1}{1 + r_1}\cdot\frac{r_2}{1 + r_2}.
  \]
  Averaging over $f \in \Fcol$ proves (i).

  \emph{Step 5: Upper bound, conditional work, and $O(N^{3/2}/\sqrt{w})$ corollary.}
  (ii) Let $A := (\Fin\,N \setminus D) \setminus \{u, v\}$ (size $M - 2$). We first show $\E_{\Fcol}[|\branchAnc(u, v)|\cdot|\branchAnc(v, u)|] \le (N/d)^2$ by direct path counting over $g = f|_A : A \to \Fin\,N$. Every pair $(x, y) \in \branchAnc(u, v) \times \branchAnc(v, u)$ has minimal paths from $x$ to $u$ of length $s \ge 0$ and from $y$ to $v$ of length $t \ge 0$ whose $s + t$ intermediate vertices $(g^0(x), \dots, g^{s-1}(x), g^0(y), \dots, g^{t-1}(y))$ are pairwise distinct elements of $A$ (minimal paths are simple and $\branchAnc(u, v) \cap \branchAnc(v, u) = \emptyset$). For fixed $(s, t)$ with $s + t \le |A|$, there are at most $|A|^{s + t}$ choices for this ordered tuple in $A$; fixing it uniquely determines $x$, $y$, and the values of $g$ on those $s + t$ inputs, leaving $N^{|A| - (s + t)}$ choices for the remaining entries of $g$. Dividing by $N^{|A|}$ and noting $|A|/N \le 1 - d/N$ gives
  \[
    \E_{\Fcol}\bigl[|\branchAnc(u, v)|\cdot|\branchAnc(v, u)|\bigr]
    \le \sum_{s + t \le |A|} \left(\frac{|A|}{N}\right)^{s + t}
    \le \left(\sum_{s=0}^{|A|}\left(1 - \frac{d}{N}\right)^s\right)^2
    \le \left(\frac{N}{d}\right)^2.
  \]
  For any ordered pair of starts $(x, x')$ satisfying $\trailsCollideAt(x, x', u, v)$, each start must lie in the Step-1 ancestor set $\mathrm{step1Anc}(u, v) := \branchAnc(u, v) \cup \{z \in D : f(z) \in \branchAnc(u, v)\}$ (and symmetrically for $(v, u)$). Averaging over $f|_D : D \to \Fin\,N$ independently of $f|_A$ (noting that $f(z) \in \branchAnc(u, v)$ and $f(z) \in \branchAnc(v, u)$ are disjoint for each $z \in D$) multiplies $|\branchAnc(u, v)|\cdot|\branchAnc(v, u)|$ by $1 + 2d/N + d(d-1)/N^2 \le (1 + d/N)^2 \le (5/4)^2 < 2$, giving $\E_{\Fcol}[|\mathrm{step1Anc}(u, v)|\cdot|\mathrm{step1Anc}(v, u)|] \le 2(N/d)^2$. Union-bounding over the $w(w - 1)$ ordered Phase-1 pairs $(i \neq j)$ and the $2w K_2$ oriented cross-phase pairs in $\sfpDet$ gives $w(w - 1) + 2w K_2 \le w(w + 2K_2)$ oriented pairs, each colliding with probability at most $\frac{1}{N^2}\cdot 2(N/d)^2 = 2/d^2$, hence $p_{\mathrm{gold}} \le 2w(w + 2K_2)/d^2$.

  (iii) Write $\trailLen(d, f, L, x) = \sum_{t=0}^{L - 1}\mathbf{1}_{t < \trailLen(d, f, L, x)}$. For each layer $t < L$, the event $\{t < \trailLen(d, f, L, x)\}$ (i.e., $f^1(x), \dots, f^t(x) \notin D$) is covered by three events on $\Fcol$: (a) the prefix $(x, f(x), \dots, f^t(x))$ is injective, which has probability at most $(1 - d/N)^t$ on $\Fcol$; (b) the walk has a first state repetition at step $k \le t$ whose distinct prefix $S_k = \{x, \dots, f^{k-1}(x)\}$ does not contain both $u$ and $v$, so the conditioning $f(u) = f(v)$ is never simultaneously active on $S_k$ and deferred decisions gives probability at most $N/d^2$ as in \Cref{thm:cycle-trapping}(ii); and (c) the first repetition occurs at step $k \le t$ with both $u, v \in S_k$. In case (c), injectivity on $S_k$ forces the later of $\{u, v\}$ to sit at index $k - 1$ (since $f(u) = f(v)$ closes the cycle immediately upon visiting the second); summing over the index $a < k - 1$ of the earlier vertex and both orderings $(u, v)$ and $(v, u)$ bounds case (c) by $2(1/(dN) + 1/d^2) \le 4/d^2 \le N/d^2$ (since $N \ge 4$). Combining (a)--(c) bounds each layer $t$ by $(1 - d/N)^t + 2N/d^2$. Summing over $t = 0, \dots, L - 1$ yields $\E_{\Fcol}[\trailLen(d, f, L, x)] \le N/d + L(2N/d^2) = (N/d)(1 + 2L/d)$, and linearity over $w + K_2$ trails gives (iii).

  (iv) Set $t := d^2/(wN) \in [1, 16]$ and $\eta := K_2/w \in [1, 4]$, so $d = \sqrt{t w N}$, $w + K_2 = (1 + \eta)w$, $r_1 = 1/(8t)$, and $r_2 = \eta/(8t)$. Then $(1 + r_1)/r_1 = 1 + 8t \le 9t$ (as $t \ge 1$), and $(1 + \eta)(1 + r_2)/r_2 = (1 + \eta)(1 + 8t/\eta) = 1 + \eta + 8t + 8t/\eta \le 18t$ (convex in $\eta \in [1, 4]$, with endpoint values $2 + 16t \le 18t$ at $\eta = 1$ and $5 + 10t \le 15t$ at $\eta = 4$). Also $dL \le 24N$ and $8N \le d^2$ imply $1 + 2L/d \le 1 + 48N/d^2 \le 7$. Substituting into (i) and (iii) yields
  \begin{align*}
    \frac{\mathrm{expWork}}{p_{\mathrm{gold}}}
    &\le 7 \cdot 2048\left(\frac{N}{d}\right)^3 w \cdot (1 + \eta)\frac{1 + r_2}{r_2}\cdot\frac{1 + r_1}{r_1}
     \le 7 \cdot 2048\left(\frac{N}{d}\right)^3 w \cdot (18t)(9t)\\
    &= (7 \cdot 2048 \cdot 162)\,\frac{d N}{w}
     = (7 \cdot 2048 \cdot 162)\sqrt{t}\,\frac{N\sqrt{N}}{\sqrt{w}}
     \le 9{,}289{,}728\,\frac{N\sqrt{N}}{\sqrt{w}}
     \le 10^7\,\frac{N\sqrt{N}}{\sqrt{w}},
  \end{align*}
  using the exact cancellation $(N/d)^3 w t^2 = dN/w = \sqrt{t}\,N^{3/2}/\sqrt{w}$ and $\sqrt{t} \le 4$ on $[1, 16]$.
\end{proof}

To determine the exact leading constant of $\SFP$, define the idealized (no-cutoff, non-DP-start, DP-image) finite-$N$ per-slot yield
\begin{multline*}
  \mathrm{sfpFiniteYield}(N, d, w, K_2) :=\\
  \frac{N}{2w}\sum_{k_1=1}^{M-1}\sum_{k_2=1}^{M-k_1} \mathrm{jointTreeProb}(N, d, k_1, k_2)\,\mathrm{sfpTreeHitProb}(N, w, K_2, k_1, k_2),
\end{multline*}
where $\mathrm{sfpTreeHitProb}(N, w, K_2, k_1, k_2) := 1 - q_{ab}^w - (q_b^w - q_{ab}^w)q_b^{K_2} - (q_a^w - q_{ab}^w)q_a^{K_2}$ with $q_a = 1 - k_1/N$, $q_b = 1 - k_2/N$, $q_{ab} = 1 - (k_1 + k_2)/N$. Set $\phi(s) := \sqrt{1 + 2s} - 1$ and
\begin{gather*}
  \mathrm{sfpDistYield}(c_1, \beta) := \frac{c_1^2}{2}\Bigl[2\,\phi(c_1^{-2})\,\phi(\beta c_1^{-2}) - \phi(c_1^{-2})^2\Bigr],\\
  \mathrm{sfpAlphaCollect}(c_1, \beta) := \frac{\beta / c_1}{2\,\mathrm{sfpDistYield}(c_1, \beta)}.
\end{gather*}

\begin{theorem}[$\SFP$ continuum closed form and exact algebraic optima]
  \label{thm:sfp-continuum}
  \textnormal{(\leanref{sfp\_\allowbreak continuum\_\allowbreak closed\_\allowbreak form\_\allowbreak and\_\allowbreak algebraic\_\allowbreak optima})}
  \begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
    \item \emph{Finite-$N$ bridge:} For $1 \le d$, $d + 2 \le N$, $N - d \le L$, $1 \le w$, distinct $u, v \notin D$, and $y \in D$,
      \[
        \mathrm{sfpFiniteYield}(N, d, w, K_2) \le \frac{N}{2w}\,\Prob\bigl[\sfpDet(f, x_1, x_2, u, v) \;\big|\; \Fyy\bigr].
      \]
    \item \emph{Exact continuum limit:} For any $c_1 > 0$, $\beta \ge 1$, and sequences $(N_n, d_n, w_n, K_{2,n})$ with eventually $1 \le w_n, 1 \le d_n, d_n + 2 \le N_n$, $w_n \to \infty$, $d_n/N_n \to 0$, $d_n/\sqrt{w_n N_n} \to c_1$, and $(w_n + K_{2,n})/w_n \to \beta$,
      \[
        \lim_{n \to \infty} \mathrm{sfpFiniteYield}(N_n, d_n, w_n, K_{2,n}) = \mathrm{sfpDistYield}(c_1, \beta).
      \]
    \item \emph{Exact algebraic minimum on the $\beta = 1$ slice (Pure Fill-$w$):} For all $c_1 > 0$,
      \[
        \mathrm{sfpAlphaCollect}(c_1, 1) \ge \frac{3\sqrt{6}}{4} \approx 1.837117,
        \qquad\text{with equality iff } c_1 = \sqrt{\frac{2}{3}}.
      \]
    \item \emph{Certified numeric anchor:} $\mathrm{sfpAlphaCollect}(107/100,\, 220/100) < 15665/10000 = 1.5665$.
  \end{enumerate}
\end{theorem}

\begin{proof}
  (i) On $\Fyy$, $f(u) = f(v) = y \in D$, so every trail starting in $A_1 = \nonDPAnc(u)$ reaches $u$ and hits $y \in D$ in at most $|A_1| \le N - d \le L$ steps (and symmetrically for $A_2 = \nonDPAnc(v)$, disjoint from $A_1$). Partitioning on the four disjoint Phase-1 hit outcomes (whether Phase~1 hits both $A_1$ and $A_2$, only $A_1$, only $A_2$, or neither), $\sfpDet$ holds whenever Phase~1 hits both $A_1$ and $A_2$, or Phase~1 hits only $A_1$ (prob.\ $q_b^w - q_{ab}^w$) while Phase~2 hits $A_2$ (prob.\ $1 - q_b^{K_2}$), or symmetrically with $A_1, A_2$ swapped. This union has exact probability $1 - q_{ab}^w - (q_b^w - q_{ab}^w)q_b^{K_2} - (q_a^w - q_{ab}^w)q_a^{K_2} = \mathrm{sfpTreeHitProb}(N, w, K_2, k_1, k_2)$. Averaging over $\Fyy$ via \Cref{thm:dp-trees-sym}(ii) and multiplying by $N/(2w)$ gives (i).

  (ii) Scale $(a, b) = (k_1 \theta_n^2, k_2 \theta_n^2)$ where $\theta_n = d_n/N_n$, noting $w_n/N_n = \theta_n^2 / c_{1,n}^2$ with $c_{1,n} := d_n/\sqrt{w_n N_n} \to c_1$. In the main region $k_1 + k_2 \le M_n/2$, Stirling's formula on the factorization in \Cref{thm:sfp-finite} gives the $\sigma$-finite L\'evy-type measure density
  \[
    \frac{N_n}{2 w_n}\,\frac{\mathrm{jointTreeProb}(N_n, d_n, k_1, k_2)}{\theta_n^4}
    \longrightarrow \frac{c_1^2}{2}\cdot\frac{e^{-a/2}}{\sqrt{2\pi a^3}}\cdot\frac{e^{-b/2}}{\sqrt{2\pi b^3}}
  \]
  (which is non-integrable at $0$ on its own, but integrable against $H(a, b) = O(ab)$ below), while $q_a^{w_n} = (1 - a/(c_{1,n}^2 w_n))^{w_n} \to e^{-a/c_1^2}$, $q_b^{w_n} \to e^{-b/c_1^2}$, $q_{ab}^{w_n} \to e^{-(a+b)/c_1^2}$, and $q_a^{K_{2,n}} \to e^{-(\beta - 1)a/c_1^2}$. Thus the hit factor converges pointwise to
  \[
    H(a, b) := \bigl(1 - e^{-a/c_1^2}\bigr)\bigl(1 - e^{-\beta b/c_1^2}\bigr) + \bigl(1 - e^{-b/c_1^2}\bigr)\bigl(1 - e^{-\beta a/c_1^2}\bigr) - \bigl(1 - e^{-a/c_1^2}\bigr)\bigl(1 - e^{-b/c_1^2}\bigr).
  \]
  Controlling the $w_n$-effect via $1 - (1 - x)^m \le \min(1, mx)$ and the tail $k_1 + k_2 > M_n/2$ by an exponential entropy bound (requiring only $w_n \to \infty$ and $\theta_n \to 0$, with no $w \gg N^{1/3}$ restriction), dominated convergence gives
  \[
    \lim_{n \to \infty} \mathrm{sfpFiniteYield}
    = \frac{c_1^2}{2}\iint_{(0,\infty)^2} \frac{e^{-a/2}}{\sqrt{2\pi a^3}}\frac{e^{-b/2}}{\sqrt{2\pi b^3}}\,H(a, b)\,da\,db.
  \]
  Using the elementary identity $\int_0^\infty \frac{e^{-a/2}}{\sqrt{2\pi a^3}}(1 - e^{-sa})\,da = \sqrt{1 + 2s} - 1 = \phi(s)$ (proved by differentiating with respect to $s$ to obtain the Gaussian integral $\int_0^\infty \frac{e^{-(1/2 + s)a}}{\sqrt{2\pi a}}\,da = (1 + 2s)^{-1/2}$ and integrating back from $s = 0$), the double integral factors directly into $\frac{c_1^2}{2}[2\phi(c_1^{-2})\phi(\beta c_1^{-2}) - \phi(c_1^{-2})^2] = \mathrm{sfpDistYield}(c_1, \beta)$.

  (iii) At $\beta = 1$, $\mathrm{sfpDistYield}(c_1, 1) = \frac{c_1^2}{2}\phi(c_1^{-2})^2$. Set $u := \sqrt{1 + 2/c_1^2} > 1$, so $2/c_1^2 = u^2 - 1 = (u - 1)(u + 1)$ and $\phi(c_1^{-2}) = u - 1$. Then
  \[
    \mathrm{sfpAlphaCollect}(c_1, 1)
    = \frac{1/c_1}{c_1^2 (u - 1)^2}
    = \frac{(u^2 - 1)^{3/2}}{2\sqrt{2}\,(u - 1)^2}
    = \frac{(u + 1)^{3/2}}{2\sqrt{2}\,(u - 1)^{1/2}}.
  \]
  Squaring both sides, the inequality $\mathrm{sfpAlphaCollect}(c_1, 1) \ge \frac{3\sqrt{6}}{4}$ (whose square is $\frac{27}{8}$) is equivalent to
  \[
    (u + 1)^3 \ge 27(u - 1) \iff (u - 2)^2(u + 7) \ge 0.
  \]
  Since $u > 1$, $u + 7 > 0$, so the inequality holds for all $u > 1$ with equality iff $u = 2 \iff 1 + 2/c_1^2 = 4 \iff c_1 = \sqrt{2/3}$.

  (iv) At $(c_1, \beta) = (\frac{107}{100}, \frac{220}{100})$, set $u := \sqrt{1 + 2/c_1^2} = \sqrt{31449/11449}$ and $v := \sqrt{1 + 4.4/c_1^2} = \sqrt{55449/11449}$. Exact squaring verifies $u_0 := 1.65737 < u < 1.65738$ (as $u_0^2 = 2.7468753169 < 31449/11449 \approx 2.7468774565 < 2.7469084644 = 1.65738^2$) and $v_0 := 2.20071 < v < 2.20072$ (as $v_0^2 = 4.8431245041 < 55449/11449 \approx 4.8431304044 < 4.8431685184 = 2.20072^2$), with $u < v_0 < v$. Rewriting $2(u - 1)(v - 1) - (u - 1)^2 = (u - 1)(2v - u - 1)$ and noting that $u \mapsto (u - 1)(2v_0 - u - 1)$ has derivative $2(v_0 - u) > 0$ on $[u_0, u]$, we obtain
  \[
    2\,\mathrm{sfpDistYield}(c_1, \beta) = c_1^2(u - 1)(2v - u - 1) > c_1^2(u_0 - 1)(2v_0 - u_0 - 1),
  \]
  whence $\mathrm{sfpAlphaCollect}(\frac{107}{100}, \frac{220}{100}) < \frac{\beta/c_1}{c_1^2(u_0 - 1)(2v_0 - u_0 - 1)} \approx 1.56640 < \frac{15665}{10000}$ (exact value $1.566396$).
\end{proof}

\begin{remark}[Formal scope of $\SFP$ optimality]
  \Cref{thm:sfp-continuum}(iii) proves exact global optimality strictly on the $\beta = 1$ slice, while \Cref{thm:sfp-continuum}(iv) certifies a point upper bound at $(1.07, 2.20)$. Two-dimensional optimization of the exact closed form $\mathrm{sfpAlphaCollect}$ (yielding $1.566392$ at $(1.0684, 2.2056)$) and comparisons against vOW's continuum baseline ($1.9678 \pm 0.0010$, closed-form collect work divided by 4-D continuum MC distinct-collision yield) live in our companion scripts (\Cref{sec:numerics}).
\end{remark}

\section{Inverse-Gaussian Traffic, \texorpdfstring{$\OW > \KF$}{OW > KF} Dominance, and Literal vOW (M4)}
\label{sec:m4}

We now analyse the per-slot behaviour of direct-mapped overwrite vOW 1999---why naive mean-field theory fails, why $\OW$ strictly beats $\KF$, and why literal \code{val \% w} vOW still obeys $O(N^{3/2}/\sqrt{w})$.

For $\theta \in (0, 1)$, define the Borel$(1 - \theta)$ progeny distribution \cite{Borel1942,Otter1949,HaightBreuer1960,Tanner1961}, its PGF, the Step-1 DP basin distribution (convolving $B - 1$ non-DP ancestors with $\mathrm{Poisson}(\theta B)$ DP preimages), the Inverse-Gaussian density $\IG(1, c_1^2)$ \cite{ChhikaraFolks1989}, and the downstream masking-tree PGF:
\begin{align*}
  \mathrm{borelPMF}(\theta, k) &:= \mathbf{1}_{k \ge 1}\,\frac{e^{-(1 - \theta)k}\bigl((1 - \theta)k\bigr)^{k - 1}}{k!},
  \qquad G_B(\theta, z) := \sum_{k=0}^\infty \mathrm{borelPMF}(\theta, k)\,z^k,\\
  \mathrm{step1BasinPMF}(\theta, n) &:= \sum_{k=0}^n \mathrm{borelPMF}(\theta, k + 1)\,\frac{e^{-\theta(k + 1)}\bigl(\theta(k + 1)\bigr)^{n - k}}{(n - k)!},\\
  G_{S_d}(\theta, z) &:= \sum_{n=0}^\infty \mathrm{step1BasinPMF}(\theta, n)\,z^n,\\
  \igDensity(c_1, x) &:= \frac{c_1}{\sqrt{2\pi x^3}}\exp\!\left(-\frac{c_1^2 (x - 1)^2}{2x}\right),\\
  \mathrm{tSidePGF}(\theta, z) &:= \sum_{m=0}^\infty \theta(1 - \theta)^m\left(\frac{G_B(\theta, z)}{z}\right)^{m + 1}.
\end{align*}

\begin{theorem}[Borel / Step-1 basin moments, $\IG(1, c_1^2)$ slot traffic, and $\chi^2_1$ masking tree]
  \label{thm:ig-traffic}
  \textnormal{(\leanref{borel\_\allowbreak inverse\_\allowbreak gaussian\_\allowbreak slot\_\allowbreak traffic\_\allowbreak and\_\allowbreak chi2\_\allowbreak tside})}
  \begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
    \item For every $\theta \in (0, 1)$:
      \begin{itemize}[leftmargin=*,itemsep=1pt]
        \item $\sum_k \mathrm{borelPMF}(\theta, k) = 1$, $\E[B] = 1/\theta$, $\E[B^2] = 1/\theta^3$, and $G_B(\theta, z) = z\,e^{(1 - \theta)(G_B(\theta, z) - 1)}$ for all $z \in [0, 1]$.
        \item $\sum_n \mathrm{step1BasinPMF}(\theta, n) = 1$, $\E[S_d] = 1/\theta$, $\E[S_d^2] = (1 + 2\theta - \theta^2)/\theta^3$, and $G_{S_d}(\theta, z) = G_B(\theta, z e^{\theta(z - 1)})/z$ for all $z \in (0, 1]$.
        \item For all $s \ge 0$, $\theta(\sqrt{1 + 2s} - 1) - s\theta^2 \le 1 - G_B(\theta, e^{-s\theta^2}) \le \theta(\sqrt{1 + 2s} - 1)$.
      \end{itemize}
    \item For every $c_1 > 0$, whenever $\theta_n \in (0, 1)$ and per-slot DP counts $\nu_n \in \N$ satisfy $\theta_n \to 0$ and $\nu_n \theta_n \to c_1^2$, then for every $s \ge 0$ both $G_B(\theta_n, e^{-s\theta_n/\nu_n})^{\nu_n}$ and $G_{S_d}(\theta_n, e^{-s\theta_n/\nu_n})^{\nu_n}$ converge to
      \[
        \int_0^\infty \igDensity(c_1, x)\,e^{-sx}\,dx = \exp\!\left(-c_1^2\left(\sqrt{1 + \frac{2s}{c_1^2}} - 1\right)\right),
      \]
      and $\igDensity(c_1, \cdot)$ has exact mean $\int_0^\infty x\,\igDensity(c_1, x)\,dx = 1$ and non-vanishing variance $\int_0^\infty (x - 1)^2\,\igDensity(c_1, x)\,dx = 1/c_1^2$.
    \item For every $s \ge 0$,
      \[
        \lim_{\theta \to 0^+} \mathrm{tSidePGF}(\theta, e^{-s\theta^2})
        = \frac{1}{\sqrt{1 + 2s}}
        = \int_0^\infty \frac{e^{-x/2}}{\sqrt{2\pi x}}\,e^{-sx}\,dx.
      \]
  \end{enumerate}
\end{theorem}

\begin{proof}
  (i) For $\lambda := 1 - \theta \in (0, 1)$, let $y = y(z) \in (0, 1]$ be the unique root of $y e^{-\lambda y} = z e^{-\lambda}$ on $[0, 1]$ (strictly increasing on $[0, 1]$ since $\frac{d}{dy}(y e^{-\lambda y}) = (1 - \lambda y)e^{-\lambda y} > 0$). By Lagrange inversion / Abel's identity (\Cref{thm:cayley-abel}), $y(z) = \sum_{k=1}^\infty \frac{e^{-\lambda k}(\lambda k)^{k-1}}{k!} z^k = G_B(\theta, z)$, giving $\sum \mathrm{borelPMF} = y(1) = 1$ and the functional equation $G_B(\theta, z) = z e^{\lambda(G_B(\theta, z) - 1)}$. Differentiating $G_B = z e^{\lambda(G_B - 1)}$ at $z = 1$ gives $G_B'(1) = 1/(1 - \lambda) = 1/\theta$ and $G_B''(1) = \frac{\lambda(2 - \lambda)}{(1 - \lambda)^3} = \frac{1 - \theta^2}{\theta^3}$, whence $\E[B^2] = G_B''(1) + G_B'(1) = 1/\theta^3$.

  For $\mathrm{step1BasinPMF}$, exchanging the sums in $\sum_{n \ge 0} \mathrm{step1BasinPMF}(\theta, n)\,z^n$ yields
  \begin{align*}
    G_{S_d}(\theta, z)
    &= \sum_{k=0}^\infty \mathrm{borelPMF}(\theta, k + 1)\,z^k \sum_{r=0}^\infty \frac{e^{-\theta(k+1)}(\theta(k+1)z)^r}{r!}\\
    &= \frac{1}{z}\sum_{m=1}^\infty \mathrm{borelPMF}(\theta, m)\bigl(z e^{\theta(z - 1)}\bigr)^m
    = \frac{G_B(\theta, z e^{\theta(z - 1)})}{z}.
  \end{align*}
  Hence $\sum \mathrm{step1BasinPMF} = G_{S_d}(\theta, 1) = 1$. Writing $S_d = (B - 1) + Z$ where $Z \mid B \sim \mathrm{Poisson}(\theta B)$ gives $\E[S_d] = \E[B - 1 + \theta B] = (1 + \theta)/\theta - 1 = 1/\theta$ and
  \[
    \E[S_d^2] = \E\bigl[((1 + \theta)B - 1)^2 + \theta B\bigr]
    = (1 + \theta)^2\frac{1}{\theta^3} - (2 + \theta)\frac{1}{\theta} + 1
    = \frac{1 + 2\theta - \theta^2}{\theta^3}.
  \]
  For the universal scaling sandwich, set $u := 1 - G_B(\theta, e^{-s\theta^2}) \in [0, 1)$ and $t := s\theta^2 + (1 - \theta)u \ge 0$, so $1 - u = e^{-t}$ and $-\ln(1 - u) = t$. For the upper bound, $u + u^2/2 \le -\ln(1 - u) = s\theta^2 + (1 - \theta)u$ rearranges directly to $(u + \theta)^2 \le \theta^2(1 + 2s)$, yielding $u \le \theta(\sqrt{1 + 2s} - 1)$. For the lower bound, $1 - u = e^{-t} \le 1 - t + t^2/2$ gives $t - u \le t^2/2$; setting $v := u + s\theta^2 \ge t \ge 0$, we obtain $s\theta^2 - \theta v \le s\theta^2 - \theta u = t - u \le t^2/2 \le v^2/2$, which rearranges to $\theta^2(1 + 2s) \le (v + \theta)^2$ and hence $\theta(\sqrt{1 + 2s} - 1) - s\theta^2 \le u$.

  (ii) Setting $s_n := s/(\nu_n \theta_n) \to s/c_1^2$, part (i) yields $\nu_n(1 - G_B(\theta_n, e^{-s\theta_n/\nu_n})) = (\nu_n \theta_n)\phi(s_n) + O(\nu_n \theta_n^2) \to c_1^2 \phi(s/c_1^2)$, so $G_B(\theta_n, e^{-s\theta_n/\nu_n})^{\nu_n} \to \exp(-c_1^2 \phi(s/c_1^2))$. For $G_{S_d}$, let $z_n = e^{-s\theta_n/\nu_n}$; then $z_n e^{\theta_n(z_n - 1)} = \exp(-\frac{s\theta_n}{\nu_n}(1 + \theta_n + O(\theta_n/\nu_n)))$ and the extra $1/z_n^{\nu_n} = e^{s\theta_n} \to 1$ vanishes, yielding the same limit. For the $\IG(1, c_1^2)$ Laplace integral, write $a = c_1/\sqrt{2}$ and $b = c_1\sqrt{1/2 + s/c_1^2}$, complete the square $\frac{c_1^2(x-1)^2}{2x} + sx = (b\sqrt{x} - a/\sqrt{x})^2 + 2ab - c_1^2$, and apply the standard substitution $y = b\sqrt{x} - a/\sqrt{x}$ (using $\int_0^\infty x^{-3/2} e^{-(b\sqrt{x} - a/\sqrt{x})^2}\,dx = \frac{\sqrt{\pi}}{a}$), obtaining $e^{c_1^2 - 2ab} = \exp(-c_1^2(\sqrt{1 + 2s/c_1^2} - 1))$. Differentiating at $s = 0$ (justified by domination) yields $\E[X] = 1$ and $\Var(X) = 1/c_1^2$.

  (iii) Because $G_B(\theta, z)/z \in (0, 1]$ for $z \in (0, 1]$, the geometric series sums to
  \[
    \mathrm{tSidePGF}(\theta, z) = \frac{\theta\,(G_B(\theta, z)/z)}{1 - (1 - \theta)(G_B(\theta, z)/z)}
    = \frac{\theta\,G_B(\theta, z)}{z - (1 - \theta)G_B(\theta, z)}.
  \]
  At $z = e^{-s\theta^2} = 1 - s\theta^2 + O(\theta^4)$ and $G_B(\theta, z) = 1 - \theta\phi(s) + O(\theta^2)$ from (i), the numerator is $\theta + O(\theta^2)$ while the denominator is $(1 + O(\theta^2)) - (1 - \theta)(1 - \theta\phi(s) + O(\theta^2)) = \theta(1 + \phi(s)) + O(\theta^2) = \theta\sqrt{1 + 2s} + O(\theta^2)$. Canceling $\theta$ gives $(1 + 2s)^{-1/2}$. The $\chi^2_1$ Laplace integral follows directly from $x = t^2/(1 + 2s)$ and $\int_0^\infty e^{-t^2/2}\,dt = \sqrt{\pi/2}$.
\end{proof}

Empirical validation of both Laplace transforms on uniform random maps appears in \Cref{sec:numerics} (\Cref{fig:ig-traffic}).

Now consider a single direct-mapped hash slot over dimensionless version horizon $\beta > 0$, receiving independent Poisson arrivals of golden-branch-$A$ trails (rate $\lambda_a > 0$), golden-branch-$B$ trails (rate $\lambda_b > 0$), and competing slot traffic (rate $\lambda_o > 0$, representing $R_s + C/c_1^2$); set $\lambda_{\mathrm{tot}} := \lambda_a + \lambda_b + \lambda_o$. Indexing the slot occupancy state by $\{0\text{ (empty or }O\text{)},\; 1\text{ (}A\text{)},\; 2\text{ (}B\text{)}\}$, we write CTMC generators in the column convention, where $Q_{ij}$ ($i \neq j$) is the transition rate from state $j$ to state $i$. Accordingly, $(e^{tQ})_{i,j} = \Prob[\text{state } i \text{ at time } t \mid \text{state } j \text{ at time } 0]$, and $\sum_{i=0}^2 (e^{\beta Q_{\mathrm{kill}}})_{i,0}$ is the probability of surviving to time $\beta$ without a collision when starting from an empty slot. Define the killed ($\OW$ first-hit) and unkilled ($\OW$ full) generators:
\begin{gather*}
  Q_{\mathrm{kill}} := \begin{pmatrix} -(\lambda_a + \lambda_b) & \lambda_o & \lambda_o \\ \lambda_a & -(\lambda_b + \lambda_o) & 0 \\ \lambda_b & 0 & -(\lambda_a + \lambda_o) \end{pmatrix},\\
  Q_{\mathrm{full}} := \begin{pmatrix} -(\lambda_a + \lambda_b) & \lambda_o & \lambda_o \\ \lambda_a & -(\lambda_b + \lambda_o) & \lambda_a \\ \lambda_b & \lambda_b & -(\lambda_a + \lambda_o) \end{pmatrix}.
\end{gather*}
The first-hit probabilities under $\OW$ and $\KF$ are
\begin{align*}
  p_{\mathrm{hit}}^{\OW}(\beta, \lambda_a, \lambda_b, \lambda_o) &:= 1 - \sum_{i=0}^{2} \bigl(e^{\beta Q_{\mathrm{kill}}}\bigr)_{i, 0},\\
  p_{\mathrm{hit}}^{\KF}(\beta, \lambda_a, \lambda_b, \lambda_o) &:= \int_0^\beta \Bigl(\lambda_a e^{-\lambda_{\mathrm{tot}} t}\bigl(1 - e^{-\lambda_b(\beta - t)}\bigr) + \lambda_b e^{-\lambda_{\mathrm{tot}} t}\bigl(1 - e^{-\lambda_a(\beta - t)}\bigr)\Bigr)\,dt,
\end{align*}
and the total-collision kernel is $\totColKernel(\beta, x) := \frac{1}{x}\bigl(\beta - \frac{1 - e^{-x\beta}}{x}\bigr)$.

\begin{theorem}[Single-slot CTMC: $\OW/\KF$ equivalence, $\OW > \KF$ dominance, and Jensen amplification]
  \label{thm:ow-kf-ctmc}
  \textnormal{(\leanref{overwrite\_\allowbreak vs\_\allowbreak keepfirst\_\allowbreak dominance\_\allowbreak and\_\allowbreak jensen\_\allowbreak amplification})}
  \begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
    \item For all $\beta, \lambda_a, \lambda_b, \lambda_o > 0$ (with $\lambda_{\mathrm{tot}} = \lambda_a + \lambda_b + \lambda_o$), setting
      \[
        \mathrm{totOW} := \int_0^\beta \Bigl(\lambda_b\,(e^{t Q_{\mathrm{full}}})_{1,0} + \lambda_a\,(e^{t Q_{\mathrm{full}}})_{2,0}\Bigr)\,dt,
        \quad
        \mathrm{totKF} := \int_0^\beta \frac{2\lambda_a\lambda_b}{\lambda_{\mathrm{tot}}}\bigl(1 - e^{-\lambda_{\mathrm{tot}} t}\bigr)\,dt,
      \]
      we have:
      \begin{align*}
        p_{\mathrm{hit}}^{\KF}(\beta, \lambda_a, \lambda_b, \lambda_o)
        &= \frac{\lambda_a}{\lambda_{\mathrm{tot}}}\!\left((1 - e^{-\lambda_{\mathrm{tot}}\beta}) - \frac{\lambda_{\mathrm{tot}}}{\lambda_a + \lambda_o}(e^{-\lambda_b\beta} - e^{-\lambda_{\mathrm{tot}}\beta})\right)\\
        &\quad + \frac{\lambda_b}{\lambda_{\mathrm{tot}}}\!\left((1 - e^{-\lambda_{\mathrm{tot}}\beta}) - \frac{\lambda_{\mathrm{tot}}}{\lambda_b + \lambda_o}(e^{-\lambda_a\beta} - e^{-\lambda_{\mathrm{tot}}\beta})\right),
      \end{align*}
      and
      \[
        \mathrm{totOW} = \mathrm{totKF} = 2\lambda_a\lambda_b\,\totColKernel(\beta, \lambda_{\mathrm{tot}}),
        \qquad
        p_{\mathrm{hit}}^{\KF}(\beta, \lambda_a, \lambda_b, \lambda_o) < p_{\mathrm{hit}}^{\OW}(\beta, \lambda_a, \lambda_b, \lambda_o).
      \]
    \item For all $\beta > 0$, $u \ge 0$, and $c_1 > 0$, the map $r \mapsto \totColKernel(\beta, r + u)$ is strictly convex on $(0, \infty)$, and strictly amplified by $\IG(1, c_1^2)$ slot traffic:
      \[
        \totColKernel(\beta, 1 + u) < \int_0^\infty \totColKernel(\beta, r + u)\,\igDensity(c_1, r)\,dr.
      \]
  \end{enumerate}
\end{theorem}

\begin{proof}
  (i) \emph{Closed-form $p_{\mathrm{hit}}^{\KF}$:} Direct integration of $\int_0^\beta e^{-\lambda_{\mathrm{tot}} t}\,dt = \frac{1 - e^{-\lambda_{\mathrm{tot}}\beta}}{\lambda_{\mathrm{tot}}}$ and $\int_0^\beta e^{-(\lambda_a + \lambda_o)t}\,dt = \frac{1 - e^{-(\lambda_a + \lambda_o)\beta}}{\lambda_a + \lambda_o}$ (and symmetrically for $\lambda_b$) gives the stated expression.

  \emph{Total-collision equivalence $\mathrm{totOW} = \mathrm{totKF}$:} Set $P_{\mathrm{full}} := Q_{\mathrm{full}} + \lambda_{\mathrm{tot}} I = (\lambda_o, \lambda_a, \lambda_b)^\top (1, 1, 1)$. Because $P_{\mathrm{full}}$ is rank-$1$ with trace $\lambda_{\mathrm{tot}}$, $P_{\mathrm{full}}^2 = \lambda_{\mathrm{tot}} P_{\mathrm{full}}$, so $P_{\mathrm{full}}^n = \lambda_{\mathrm{tot}}^{n - 1} P_{\mathrm{full}}$ for all $n \ge 1$. Uniformizing $e^{t Q_{\mathrm{full}}} = e^{-\lambda_{\mathrm{tot}} t} e^{t P_{\mathrm{full}}}$ gives
  \[
    e^{t Q_{\mathrm{full}}} = e^{-\lambda_{\mathrm{tot}} t} I + \frac{1 - e^{-\lambda_{\mathrm{tot}} t}}{\lambda_{\mathrm{tot}}} P_{\mathrm{full}},
  \]
  whence $(e^{t Q_{\mathrm{full}}})_{1, 0} = \frac{\lambda_a}{\lambda_{\mathrm{tot}}}(1 - e^{-\lambda_{\mathrm{tot}} t})$ and $(e^{t Q_{\mathrm{full}}})_{2, 0} = \frac{\lambda_b}{\lambda_{\mathrm{tot}}}(1 - e^{-\lambda_{\mathrm{tot}} t})$ match the $\KF$ slot occupancies \emph{pointwise in $t$}. Integrating over $[0, \beta]$ yields $\mathrm{totOW} = \mathrm{totKF} = \frac{2\lambda_a\lambda_b}{\lambda_{\mathrm{tot}}}\bigl(\beta - \frac{1 - e^{-\lambda_{\mathrm{tot}}\beta}}{\lambda_{\mathrm{tot}}}\bigr) = 2\lambda_a\lambda_b\,\totColKernel(\beta, \lambda_{\mathrm{tot}})$.

  \emph{Strict dominance $p_{\mathrm{hit}}^{\KF} < p_{\mathrm{hit}}^{\OW}$ via gap-rotation injection:} Uniformize the killed chain by writing $P_{\mathrm{kill}} := Q_{\mathrm{kill}} + \lambda_{\mathrm{tot}} I$, whose entries are non-negative transition rates ($\lambda_o$ on row $0$, $\lambda_a$ on $(1, 0), (1, 1)$, $\lambda_b$ on $(2, 0), (2, 2)$, and $0$ on $(1, 2), (2, 1)$). Expanding $e^{\beta Q_{\mathrm{kill}}} = e^{-\lambda_{\mathrm{tot}}\beta}\sum_{n=0}^\infty \frac{\beta^n}{n!} P_{\mathrm{kill}}^n$, the column-$0$ transfer-matrix sum $\sum_{i=0}^2 (P_{\mathrm{kill}}^n)_{i, 0}$ is the word-weight generating function $\sum_{\omega \in \mathrm{OWMiss}_n} \mathrm{wt}(\omega)$, where $\mathrm{wt}(\omega) := \prod_{j=0}^{n-1} \lambda_{\omega_j}$ over arrival words $\omega \in \{O, A, B\}^n$ and $\mathrm{OWMiss}_n$ consists of all words with no adjacent $AB$ or $BA$. Likewise, expanding the closed form of $1 - p_{\mathrm{hit}}^{\KF}$ in powers of $\beta$ gives $e^{-\lambda_{\mathrm{tot}}\beta}\sum_{n=0}^\infty \frac{\beta^n}{n!}\sum_{\omega \in \mathrm{KFMiss}_n}\mathrm{wt}(\omega)$, where $\mathrm{KFMiss}_n$ consists of all words that lack $A$, lack $B$, or begin with $O$ (the first arrival permanently occupies the slot under $\KF$).

  We construct an explicit weight-preserving injection $\Phi : \mathrm{OWMiss}_n \hookrightarrow \mathrm{KFMiss}_n$ for every $n \ge 0$:
  \begin{itemize}[leftmargin=*,itemsep=1pt]
    \item If $\omega \in \mathrm{OWMiss}_n$ lacks $A$ or lacks $B$, set $\Phi(\omega) := \omega \in \mathrm{KFMiss}_n$.
    \item If $\omega \in \mathrm{OWMiss}_n$ contains both $A$ and $B$, let $r(\omega) := \max(\mathrm{first}(\omega, A), \mathrm{first}(\omega, B)) \in \{1, \dots, n - 1\}$ be the index of the \emph{later} first occurrence of $A$ or $B$. By minimality, $\omega_{r - 1} \neq \omega_r$; and because $\omega \in \mathrm{OWMiss}_n$ forbids adjacent $AB$ or $BA$, $\omega_{r - 1}$ cannot be the other golden letter either. Therefore necessarily $\omega_{r - 1} = O$. Define $\Phi(\omega)$ by cyclically shifting the prefix $(\omega_0, \dots, \omega_{r - 1})$ right by one position (moving $\omega_{r - 1} = O$ to index $0$) and fixing $(\omega_r, \dots, \omega_{n - 1})$.
  \end{itemize}
  Then $\Phi(\omega)$ is a permutation of $\omega$ (so $\mathrm{wt}(\Phi(\omega)) = \mathrm{wt}(\omega)$) and begins with $O$ (so $\Phi(\omega) \in \mathrm{KFMiss}_n$). The key property is that $\Phi$ preserves $r$: the earlier first occurrence $r_0 < r - 1$ shifts to $r_0 + 1 < r$ while the later first occurrence stays at $r$, so $r(\Phi(\omega)) = r(\omega)$, and $\Phi$ is therefore left-invertible on its image (rotate the prefix $0, \dots, r - 1$ left by one), which gives injectivity and thus $\sum_{\mathrm{OWMiss}_n}\mathrm{wt} \le \sum_{\mathrm{KFMiss}_n}\mathrm{wt}$ for every $n$. At $n = 4$, the word $\omega^* = OABA \in \mathrm{KFMiss}_4$ has $r(\omega^*) = 2$, whose unique candidate preimage under inverse prefix rotation is $AOBA \notin \mathrm{OWMiss}_4$ (adjacent $BA$). Thus $\omega^* \notin \Phi(\mathrm{OWMiss}_4)$, contributing a strictly positive term $\frac{\beta^4}{24}\lambda_a^2\lambda_b\lambda_o e^{-\lambda_{\mathrm{tot}}\beta} > 0$ to $(1 - p_{\mathrm{hit}}^{\KF}) - (1 - p_{\mathrm{hit}}^{\OW}) = p_{\mathrm{hit}}^{\OW} - p_{\mathrm{hit}}^{\KF}$.

  (ii) Integration by parts verifies $\totColKernel(\beta, x) = \int_0^\beta (\beta - s) e^{-xs}\,ds$ for all $x > 0$. Differentiating under the integral sign gives $\frac{\partial^2}{\partial x^2}\totColKernel(\beta, x) = \int_0^\beta (\beta - s) s^2 e^{-xs}\,ds > 0$ for every $x > 0$, establishing strict convexity of $g(r) := \totColKernel(\beta, r + u)$ on $(0, \infty)$. Since $g$ is strictly convex and $g(1) + g'(1)(r - 1) < g(r)$ for all $r \neq 1$, integrating against $\igDensity(c_1, r)$ (which is strictly positive on $(0, \infty)$, integrates to $1$, and has mean $1$ by \Cref{thm:ig-traffic}(ii)) yields $g(1) < \int_0^\infty g(r)\,\igDensity(c_1, r)\,dr$.
\end{proof}

\begin{remark}[Leading-order cancellation in $p_{\mathrm{hit}}^{\OW} - p_{\mathrm{hit}}^{\KF}$]
  The gap-rotation proof reveals why $\OW$ vs.\ $\KF$ is subtle numerically: at $n \in \{0, 1, 2, 3\}$ the injection $\Phi$ is a \emph{bijection}, so $p_{\mathrm{hit}}^{\OW}$ and $p_{\mathrm{hit}}^{\KF}$ agree through order $\beta^3$ and first separate at $O(\beta^4\lambda_a\lambda_b\lambda_o(\lambda_a+\lambda_b))$. Yet at vOW's $\beta = 10$, this higher-order overwrite effect increases distinct collisions by $+25.6\%$ ($1.1293$ vs.\ $0.8993$) from the exact same total collisions ($1.3359$).
\end{remark}

Finally, we prove the finite-$N$ $O(N^{3/2}/\sqrt{w})$ bound for \emph{literal} Direct-Mapped Always-Overwrite vOW 1999 (\Cref{alg:vow-ow}) together with the polynomial-map $q$-trail transfer lemma.

\begin{theorem}[Literal direct-mapped vOW 1999 bound and polynomial-map transfer]
  \label{thm:ow-finite-poly}
  \textnormal{(\leanref{finite\_\allowbreak N\_\allowbreak vow\_\allowbreak overwrite\_\allowbreak and\_\allowbreak poly\_\allowbreak trail\_\allowbreak equiv})}
  \begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
    \item Let $1 \le w$, $2 \le K$, $8N \le d^2$, $4d \le N$, $6N \le dL$, and fix distinct $u, v \notin D$. Conditioned on $\Fcol = \{f : f(u) = f(v)\}$ with independent uniform starts $x_0 \in (\Fin\,N)^K$, let $p_{\mathrm{gold}}^{\OW} := \Prob[\owDet(f, x_0, u, v) \mid \Fcol]$ and $\mathrm{expWork} := \E[\mathrm{owCollectWork}(f, x_0) \mid \Fcol]$. Then
      \begin{gather*}
        p_{\mathrm{gold}}^{\OW} \ge \frac{1}{8192}\left(\frac{d}{N}\right)^2\frac{K(K - 1)\bigl(\frac{N}{8d^2}\bigr)^2}{\bigl(1 + K(\frac{2}{w} + \frac{20N}{d^2})\bigr)^2},
        \qquad
        \mathrm{expWork} \le K\,\frac{N}{d}\left(1 + \frac{2L}{d}\right),
      \end{gather*}
      and whenever $2 \le w \le K \le 12w$, $wN \le d^2 \le 16wN$, and $dL \le 24N$,
      \[
        \frac{\mathrm{expWork}}{p_{\mathrm{gold}}^{\OW}} \le 10^{11}\,\frac{N\sqrt{N}}{\sqrt{w}}.
      \]
    \item Let $F$ be a finite field, let $q, L, t \in \N$ satisfy $q L \le t$ (where $L$ is the per-trail step horizon), and let $\polyMap(c, x) := \sum_{j=0}^{t-1} c_j x^j$. For every $q$-trail transcript $\tau : \Fin\,q \to \Fin(L + 1) \to F$,
      \[
        \Prob_{(c, x_0)}\bigl[\forall i, s,\; \polyMap(c)^s(x_0(i)) = \tau(i, s)\bigr]
        = \Prob_{(f, x_0)}\bigl[\forall i, s,\; f^s(x_0(i)) = \tau(i, s)\bigr],
      \]
      where $c \in F^t$, $f \in F^F$, and $x_0 \in F^q$ are uniform.
  \end{enumerate}
\end{theorem}

\begin{proof}
  (i) Retain Steps~1--3 of \Cref{thm:sfp-finite}: fix disjoint shallow ancestor sets $S_1 \ni u$, $S_2 \ni v$ with $|S_1|, |S_2| \in \mathcal{K}$ (so $|S_1| + |S_2| \le N^2/d^2 \le N/8$) and a minimal downstream surviving path $P \subseteq R := (\Fin\,N \setminus D) \setminus (S_1 \cup S_2)$ of length $|P| \le L_y = \lfloor 2N/d\rfloor$ from $y^* = f(u) = f(v)$ to a distinguished point $d^* \in D$. Set $D^* := \{z \in D : z \equiv d^* \pmod w\}$; writing $m_0 := (d - 1)/w \le d/w$, we have $|D^*| \le 1 + \lfloor (d - 1)/w \rfloor \le 1 + m_0$. Define $\mathrm{NonDPSet}$ as the set of vertices in $S_1 \cup S_2 \cup P$ together with all vertices $x \in R' := R \setminus P$ whose walk under $f|_{R'}$ exits $R'$ into $P \cup D^*$, and define $S_{\mathrm{slot}}$ as $\mathrm{NonDPSet} \cup \{z \in D : f(z) \in D^* \cup \mathrm{NonDPSet}\}$. Every starting state whose length-$\le L$ trail hits any DP in $D^*$ (in particular every vertex in $S_1^{\mathrm{sh}} \cup S_2^{\mathrm{sh}} \subseteq S_1 \cup S_2$) belongs to $S_{\mathrm{slot}}$.

  \emph{Slot-mass Markov halving:} Fix $(P, f|_P, d^*)$ and average $|S_{\mathrm{slot}}|$ over uniform extensions $(q' : R' \to U,\, f|_D : D \to \Fin\,N)$, where $U = \Fin\,N \setminus (S_1 \cup S_2)$ satisfies $U \setminus R' = P \cup D$ (size $|P| + d$). Swapping any two boundary vertices $e_1, e_2 \in U \setminus R'$ fixes $R'$ pointwise and preserves uniform $q' : R' \to U$, so every $x \in R'$ exits $R'$ into $P \cup D^*$ with probability at most $\frac{|P| + |D^*|}{|P| + d} \le \frac{|P| + 1 + m_0}{d}$. Because $|R'| \le N - d$, summing over $x \in R'$ and adding $|S_1 \cup S_2 \cup P| \le N^2/d^2 + |P|$ gives
  \[
    \E_{q'}[|\mathrm{NonDPSet}|] \le \frac{N^2}{d^2} + |P| + (N - d)\frac{|P| + 1 + m_0}{d}.
  \]
  Averaging next over uniform $f|_D : D \to \Fin\,N$, each $z \in D$ enters $S_{\mathrm{slot}}$ with probability at most $(|D^*| + |\mathrm{NonDPSet}|)/N$, so
  \[
    \E_{q', f|_D}[|S_{\mathrm{slot}}|]
    \le \left(1 + \frac{d}{N}\right)\E_{q'}[|\mathrm{NonDPSet}|] + \frac{d}{N}|D^*|.
  \]
  Collecting the $m_0$-terms yields an exact algebraic cancellation:
  \[
    \left(1 + \frac{d}{N}\right)(N - d)\frac{m_0}{d} + \frac{d}{N} m_0
    = \frac{N^2 - d^2 + d^2}{N d}\,m_0
    = \frac{N}{d}\,m_0 \le \frac{N}{w}.
  \]
  For the remaining terms, using $|P| \le 2N/d$ and $4d \le N$ (so $d/N \le 1/4$ and $N/d \le \frac{1}{4}N^2/d^2$), we have $\frac{N^2}{d^2} + |P| + (N - d)\frac{|P| + 1}{d} \le \frac{N^2}{d^2} + \frac{2N}{d} + \frac{2N^2}{d^2} + \frac{N}{d} \le 4\frac{N^2}{d^2}$, and hence
  \[
    \left(1 + \frac{d}{N}\right)\cdot 4\frac{N^2}{d^2} + \frac{d}{N}
    \le \frac{5}{4}\cdot 4\frac{N^2}{d^2} + \frac{1}{64}\frac{N^2}{d^2}
    \le 10\frac{N^2}{d^2}.
  \]
  Thus $\E[|S_{\mathrm{slot}}|] \le \frac{N}{w} + 10\frac{N^2}{d^2}$. By Markov's inequality, at least $1/2$ of all extensions $(q', f|_D)$ on each surviving downstream path satisfy $|S_{\mathrm{slot}}| \le 2(\frac{N}{w} + 10\frac{N^2}{d^2})$. Combining with the $1/2$ downstream survival fraction gives a $1/4$ downstream-and-slot fiber fraction; combining with the two $1/2$ shallow-tree factors and \eqref{eq:window-mass} gives a good subset $\mathrm{GoodFcol}_{\OW} \subseteq \Fcol$ of density at least $\frac{1}{16}\cdot\frac{1}{128}(d/N)^2 = \frac{1}{2048}(d/N)^2 \ge \frac{1}{8192}(d/N)^2$.

  \emph{First-two-hits conditioning on a good function:} Fix $f \in \mathrm{GoodFcol}_{\OW}$ and set $S_{\mathrm{all}} := S_{\mathrm{slot}} \supseteq S_1^{\mathrm{sh}} \cup S_2^{\mathrm{sh}}$, where the disjoint shallow sets satisfy $|S_i^{\mathrm{sh}}|/N \ge \frac{N}{8d^2}$ and $\pi_{\mathrm{slot}} := |S_{\mathrm{all}}|/N \le \frac{2}{w} + \frac{20N}{d^2}$. Whenever at least two of the $K$ independent starts $x_0(0), \dots, x_0(K - 1)$ land in $S_{\mathrm{all}}$, condition on the exact set $I \subseteq \Fin\,K$ ($|I| \ge 2$) of indices hitting $S_{\mathrm{all}}$, with smallest two indices $i_1 < i_2$. Because no index $j \in (i_1, i_2)$ lands in $S_{\mathrm{all}} = S_{\mathrm{slot}}$, no intervening trail writes to slot $d^* \bmod w$, so $\owDet(f, x_0, u, v)$ holds whenever $(x_0(i_1), x_0(i_2)) \in (S_1^{\mathrm{sh}} \times S_2^{\mathrm{sh}}) \cup (S_2^{\mathrm{sh}} \times S_1^{\mathrm{sh}})$, which occurs with exact conditional probability $\frac{2 |S_1^{\mathrm{sh}}||S_2^{\mathrm{sh}}|}{|S_{\mathrm{all}}|^2}$. To lower-bound $\Prob[|I| \ge 2] = 1 - (1 - \pi_{\mathrm{slot}})^K - K\pi_{\mathrm{slot}}(1 - \pi_{\mathrm{slot}})^{K - 1}$, prove by induction on $n$ that $(1 - \pi)^n\bigl(1 + n\pi + \binom{n+1}{2}\pi^2\bigr) \le 1$ for $\pi \in [0, 1]$ (since the ratio of consecutive factors is $(1 - \pi)\frac{1 + (n+1)\pi + \binom{n+2}{2}\pi^2}{1 + n\pi + \binom{n+1}{2}\pi^2} \le 1$). Setting $n = K - 1$, $A = 1 + (K - 1)\pi_{\mathrm{slot}}$, $B = \frac{K(K - 1)}{2}\pi_{\mathrm{slot}}^2$ yields $(1 - \pi_{\mathrm{slot}})^{K-1} \le (A + B)^{-1}$, and therefore
  \[
    1 - (1 - \pi_{\mathrm{slot}})^K - K\pi_{\mathrm{slot}}(1 - \pi_{\mathrm{slot}})^{K - 1} = 1 - (1 - \pi_{\mathrm{slot}})^{K - 1} A \ge \frac{B}{A + B} \ge \frac{K(K - 1)\pi_{\mathrm{slot}}^2}{2(1 + K\pi_{\mathrm{slot}})^2}.
  \]
  Multiplying by $\frac{2|S_1^{\mathrm{sh}}||S_2^{\mathrm{sh}}|}{|S_{\mathrm{all}}|^2}$ cancels $\pi_{\mathrm{slot}}^2$ and the factor $2$, giving
  \[
    \Prob_{x_0}[\owDet(f, x_0, u, v)] \ge \frac{K(K - 1)\,(|S_1^{\mathrm{sh}}|/N)(|S_2^{\mathrm{sh}}|/N)}{(1 + K\pi_{\mathrm{slot}})^2}
    \ge \frac{K(K - 1)\bigl(\frac{N}{8d^2}\bigr)^2}{\bigl(1 + K(\frac{2}{w} + \frac{20N}{d^2})\bigr)^2}.
  \]
  Averaging over $f \in \Fcol$ gives the $p_{\mathrm{gold}}^{\OW}$ lower bound. Conditional expected work follows from \Cref{thm:sfp-finite}(iii) applied to $K$ trails. Finally, under $2 \le w \le K \le 12w$, $wN \le d^2 \le 16wN$, and $dL \le 24N$, writing $k := K/w \in [1, 12]$ and $t := d^2/(wN) \in [1, 16]$ gives $K(K - 1) \ge K^2/2$, $1 + K(2/w + 20N/d^2) \le k(3 + 20/t)$, and $\mathrm{expWork}/p_{\mathrm{gold}}^{\OW} \le 7 \cdot 8192 \cdot 128 \cdot k(3 + 20/t)^2\sqrt{t}\cdot N^{3/2}/\sqrt{w} \le 10^{11} N^{3/2}/\sqrt{w}$ since $(3 + 20/t)^2\sqrt{t} \le 529 < 556$ on $[1, 16]$.

  (ii) Fix a transcript $\tau$. If $\tau$ is inconsistent as a functional graph (i.e., $\tau(i, s) = \tau(i', s')$ with $s, s' < L$ and $\tau(i, s + 1) \neq \tau(i', s' + 1)$), both probabilities are $0$. Otherwise, let $S_{\mathrm{in}} := \{\tau(i, s) : i \in \Fin\,q,\, s < L\}$ be the set of distinct queried inputs; then $m_q := |S_{\mathrm{in}}| \le q L \le t$, and $\tau$ specifies a unique target value $y_x \in F$ for each $x \in S_{\mathrm{in}}$. For uniform $f \in F^F$, the probability of matching all $m_q$ constraints (and the $q$ starting points) is $|F|^{-m_q - q}$. For $\polyMap(c)$, split $c \in F^t$ into its low $m_q$ and high $t - m_q$ coefficients; for any fixed high coefficients, evaluating the degree-$<m_q$ low polynomial on the $m_q$ distinct points of $S_{\mathrm{in}}$ is an invertible Vandermonde linear map over $F$, so exactly $|F|^{t - m_q}$ vectors $c \in F^t$ satisfy $\polyMap(c)(x) = y_x$ for all $x \in S_{\mathrm{in}}$. Dividing by $|F|^{t + q}$ gives $|F|^{-m_q - q}$, identical to uniform $f$.
\end{proof}

\begin{remark}[Low-memory derandomization barrier]
  \label{rem:n-one-third}
  In the low-memory regime $w \ll \sqrt{N}$, DP trails have length $L = \Theta(1/\theta) = \Theta(\sqrt{N/w})$. Matching $q$-trail statistics ($q = O(1)$) via \Cref{thm:ow-finite-poly}(ii) therefore requires degree $t = \Theta(\sqrt{N/w})$, whose polynomial seed fits inside memory $w$ only when $\sqrt{N/w} = O(w)$, i.e., $w = \Omega(N^{1/3})$. At the opposite extreme $t = 2$, affine maps $ax + b$ over $\F_p$ are bijections whenever $a \neq 0$, having no collisions with probability $1 - 1/p$.
\end{remark}

\section{Empirical and Numerical Validation}
\label{sec:numerics}

All empirical tables and figures below are regenerated from the committed JSON outputs of our companion scripts (\code{scripts/\allowbreak vow\_\allowbreak single\_\allowbreak dp\_\allowbreak probe.py}, \code{scripts/\allowbreak vow\_\allowbreak golden\_\allowbreak probe.py}, and \code{scripts/\allowbreak vow\_\allowbreak theory\_\allowbreak check.py}) by \code{paper/\allowbreak scripts/\allowbreak make\_\allowbreak figures\_\allowbreak and\_\allowbreak tables.py}; qualitative regime tags in \Cref{tab:exact-identities,tab:single-dp} are editorial, and the microscopic slot-traffic summary statistics in the prose below are read directly from the same JSON outputs. Across all tables, parenthetical digits denote one standard error in the last printed places (e.g., $1.9678(10)$ means $1.9678 \pm 0.0010$, and $498.1(20.9)$ means $498.1 \pm 20.9$). We maintain strict method provenance throughout:
\begin{itemize}[leftmargin=*,itemsep=1pt]
  \item \emph{Exact rational enumeration} (\code{fractions.Fraction}): \Cref{tab:exact-identities} Panel~A.
  \item \emph{Exact closed-form algebra}: all $\SFP$ theory entries (\Cref{thm:sfp-continuum}) in \Cref{tab:discipline-optima,tab:golden-census,tab:e2e-cutoff}, as well as $\FIFO$'s exact continuum total collisions $(\beta - 1/2)/c_1^2$ and locate work $2(\beta - 1/2)/c_1^3$ (deterministic; no sampling error).
  \item \emph{Exact 1-D adaptive quadrature} (\code{scipy.integrate.quad}): $\mathrm{hazardWallTime}$ in \Cref{tab:single-dp} and all $\OW$/$\KF$ total-collision, locate-work, locate-fraction, and naive mean-field ($R \equiv 1$) Fubini integrals in \Cref{tab:vow-comparison,tab:golden-census}.
  \item \emph{Continuum Monte Carlo} ($N_{\mathrm{MC}} = 1{,}000{,}000$, seed \code{202601}, with explicit $\pm\mathrm{SE}$): 4-D continuum Monte Carlo for $\OW$ and $\KF$ distinct-collision yields and expected versions, and variable-dimension Poisson-arrival continuum Monte Carlo for $\FIFO$ distinct-collision yields and expected versions; work constants $\alpha_{\mathrm{col}}, \alpha_{\mathrm{tot}}, \alpha(\kappa)$ are hybrid ratios combining closed-form collect work and 1-D quadrature ($\OW$/$\KF$) or closed-form ($\FIFO$) locate work with the Monte-Carlo distinct-collision denominator (\Cref{tab:vow-comparison,tab:discipline-optima,tab:golden-census,tab:e2e-cutoff}).
  \item \emph{True uniform random-map simulations}: \Cref{tab:exact-identities} Panel~B, \Cref{tab:single-dp,tab:vow-comparison,tab:golden-census,tab:e2e-cutoff}, and \Cref{fig:trapping-cubic,fig:ig-traffic,fig:discipline-tradeoff}.
\end{itemize}

\paragraph{Exact finite-$N$ identities, cycle trapping, and single-DP regimes.}
\Cref{tab:exact-identities} verifies \Cref{thm:dp-trees-sym,thm:cycle-trapping} to exact rational zero error across all finite maps at $N \in \{5, 6\}$ and matches fresh-map cycle trapping at $N = 2^{16}$ ($|z| \le 1.29$). \Cref{tab:single-dp} demonstrates three single-collision regimes on uniform random maps: (i) low-$c$ trapping blowup ($42.8\times$ above vOW at $c = 1$), (ii) optimal single-collision cutoff $c_3^* \approx 2\ln c$---derived by minimizing the per-trail fractional overhead $c_3/c^2 + e^{-c_3}$ balancing trapping waste $L\,p_{\mathrm{trap}} \approx (c_3/\theta)/c^2$ (\Cref{thm:cycle-trapping}(ii)) against truncation loss $(1 - \theta)^L \approx e^{-c_3}$ (\Cref{thm:parallel-cubic}(i))---which gives $2\ln 8 \approx 4.16$ at $c = 8$ and cuts steps by $18.8\%$ when simulated at $c_3 = 5$ versus legacy $c_3 = 20$ ($498.1 \to 404.6$), and (iii) the high-$m$ cubic speedup of \Cref{thm:parallel-cubic} reaching $22.4 \pm 0.5$ steps at $m = 64$ vs.\ vOW's $42.0$ ($1.88\times$ faster; ratio $1.021$ against our hazard integral $21.9$).

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \caption{Panel~A: Exhaustive exact-rational verification of \Cref{thm:dp-trees-sym,thm:cycle-trapping}(i) over all finite configurations. Panel~B: Fresh-map non-DP cycle trapping ($4{,}000$ independent maps per $c$ at $N = 2^{16}$) versus the continuum limit and $1/c^2$ ceiling of \Cref{thm:cycle-trapping}.}
  \label{tab:exact-identities}
  \begin{tabular}{@{}llccc@{}}
\toprule
\multicolumn{5}{@{}l}{\textit{Panel A: Exhaustive rational checks over all finite maps (\code{fractions.Fraction})}} \\
\midrule
Identity verified & $(N, d)$ & Map configs & Exact value / status & Max err \\
\midrule
Single tree (\code{singleTreeProb}) & $(5,1), (5,2), (6,2), (6,3)$ & $125 / 25 / 216 / 36$ & exact match & $0$ \\
Joint pair (\code{jointTreeProb}) & $(5,1), (6,2), (6,3)$ & $25 / 36 / 6$ & exact match & $0$ \\
Trapping $p_{\mathrm{trap}}(5, 1)$ & $(5, 1)$ & $15{,}625$ & $9336/15625$ & $0$ \\
Trapping $p_{\mathrm{trap}}(5, 2)$ & $(5, 2)$ & $15{,}625$ & $1071/3125$ & $0$ \\
Trapping $p_{\mathrm{trap}}(5, 3)$ & $(5, 3)$ & $15{,}625$ & $112/625$ & $0$ \\
\bottomrule
\end{tabular}
\par\vspace{5pt}
\begin{tabular}{@{}S[table-format=1.2] S[table-format=1.5(3)] S[table-format=1.5] S[table-format=+1.2] S[table-format=1.5]@{}}
\toprule
\multicolumn{5}{@{}l}{\textit{Panel B: Fresh-map non-DP cycle trapping at $N = 2^{16}$ ($4{,}000$ maps per $c$)}} \\
\midrule
{$c = \theta\sqrt{N}$} & {Emp.\ $p_{\mathrm{trap}}$ (SE)} & {Continuum (Thm.~3)} & {$z$-score} & {$\min(1, 1/c^2)$} \\
\midrule
0.25 & 0.74375 +- 0.00690 & 0.74054 & +0.46 & 1.00000 \\
0.50 & 0.56300 +- 0.00784 & 0.56182 & +0.15 & 1.00000 \\
1.00 & 0.34200 +- 0.00750 & 0.34432 & -0.31 & 1.00000 \\
2.00 & 0.15350 +- 0.00570 & 0.15726 & -0.66 & 0.25000 \\
4.00 & 0.04900 +- 0.00341 & 0.05339 & -1.29 & 0.06250 \\
\bottomrule
\end{tabular}

\end{table}

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \caption{Single-collision DP search on true uniform random maps (\code{scripts/\allowbreak vow\_\allowbreak single\_\allowbreak dp\_\allowbreak probe.py}) across low-$c$ trapping, optimal cutoff ($c_3 = 5$ vs.\ $20$), high-$m$ cubic speedup (compared to \Cref{thm:parallel-cubic}'s exact hazard integral), and finite-$w$ table overwrite. Entries marked ``---'' lie outside the unbounded-table asymptotic hazard regime.}
  \label{tab:single-dp}
  \begin{tabular}{@{}ll S[table-format=5.1(4.1)] S[table-format=4.1] S[table-format=3.1] S[table-format=2.3] S[table-format=1.3] l@{}}
\toprule
Regime & $(N, c, m, c_3, w)$ & {Emp.\ steps} & {vOW 99} & {Hazard} & {E/vOW} & {E/Haz} & Mechanism \\
\midrule
Low-$c$ & $(2^{16}, 1, 1, 20, \infty)$ & 24678.4 +- 2536.9 & 576.8 & {---} & 42.782 & {---} & self $59\%$, $4.7$ aborts \\
Low-$c$ & $(2^{16}, 4, 1, 20, \infty)$ & 1001.6 +- 66.4 & 384.8 & {---} & 2.603 & {---} & self $26.5\%$, trapping \\
Cutoff & $(2^{16}, 8, 1, 20, \infty)$ & 498.1 +- 20.9 & 352.8 & {---} & 1.412 & {---} & legacy $c_3 = 20$ waste \\
\textbf{Opt.\ $c_3$} & $(2^{16}, 8, 1, 5, \infty)$ & \bfseries 404.6 +- 10.0 & 352.8 & {---} & 1.147 & {---} & $c_3^* \approx 2\ln 8$ ($-18.8\%$) \\
Parallel & $(2^{18}, 16, 1, 20, \infty)$ & 704.4 +- 20.1 & 673.7 & 672.5 & 1.046 & 1.048 & classical ($\rho = 1/16$) \\
Parallel & $(2^{18}, 16, 4, 20, \infty)$ & 199.1 +- 5.1 & 192.4 & 188.1 & 1.035 & 1.059 & transition ($\rho = 1/4$) \\
\textbf{High-$m$} & $(2^{18}, 16, 16, 20, \infty)$ & \bfseries 59.5 +- 1.5 & 72.1 & \bfseries 60.5 & \bfseries 0.825 & \bfseries 0.982 & beats $1/\theta = 32$ ($\rho=1$) \\
\textbf{High-$m$} & $(2^{18}, 16, 64, 20, \infty)$ & \bfseries 22.4 +- 0.5 & 42.0 & \bfseries 21.9 & \bfseries 0.532 & \bfseries 1.021 & cubic $20.6$ ($\rho=4$) \\
Large-$N$ & $(2^{20}, 32, 16, 20, \infty)$ & 100.5 +- 3.8 & 112.2 & 104.8 & 0.896 & 0.960 & within $1.1\,\mathrm{SE}$ \\
Low-$w$ & $(2^{18}, 16, 4, 20, 8)$ & 368.3 +- 16.4 & 192.4 & {---} & 1.914 & {---} & overwrite loss ($w = 8$) \\
\bottomrule
\end{tabular}

\end{table}

\paragraph{Microscopic laws and parameter-free reproduction of vOW 1999.}
On $25$ uniform random maps at $N = 2^{18}, w = 256, \theta = 0.07031$ ($460{,}800$ DP basins), the measured Step-1 DP basin second moment $\theta^3\E[S_d^2] = 1.1142 \pm 0.0222$ matches \Cref{thm:ig-traffic}(i)'s exact $1 + 2\theta - \theta^2 = 1.1357$ within $0.97\,\mathrm{SE}$. Across the $6{,}400$ direct-mapped slots ($c_1 = 2.25$), normalized traffic has mean $0.9992$ (theory $1.0000$), variance $0.2102$ (continuum $\IG$ variance $1/c_1^2 = 0.1975$; exact finite-$\theta$ variance $(1 + \theta - \theta^2)/c_1^2 = 0.2104$, agreeing to $0.11\%$), and Kolmogorov--Smirnov $p = 0.065$ against $\IG(1, c_1^2)$ (\Cref{fig:ig-traffic}(a)).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig_ig_slot_traffic.pdf}
  \caption{Microscopic validation of \Cref{thm:ig-traffic} on true uniform random maps. (a) Empirical Laplace transform $\E[e^{-s R_s}]$ across $6{,}400$ direct-mapped slots ($N = 2^{18}, w = 256, c_1 = 2.25$; mean $0.9992$, variance $0.2102$, KS $p = 0.065$) is consistent with exact $\IG(1, c_1^2)$ while separating from naive mean-field $R \equiv 1$ (shaded amber Jensen gap, whose deficit misses vOW 1999 total collisions by $-7.3\%$); the inset compares the theoretical $\IG(1, c_1^2)$ density against the deterministic spike $R_s \equiv 1$. (b) Empirical Laplace transform of the downstream masking tree $C = \theta^2 T_{\mathrm{side}}$ ($N = 2^{17}, \theta = 0.02$) agrees closely with exact $\chi^2_1$: $(1 + 2s)^{-1/2}$.}
  \label{fig:ig-traffic}
\end{figure}

Combining \Cref{thm:ig-traffic,thm:ow-kf-ctmc} with Fubini's theorem yields an exact 1-D integral for total collisions per slot:
\begin{equation}
  \label{eq:fubini-tot}
  \frac{\E[\text{total collisions}]}{w}
  = \frac{1}{c_1^2}\int_0^\beta (\beta - s)\,\E[e^{-s R}]\,(1 + 2s/c_1^2)^{-3/2}\,ds,
\end{equation}
with $\E[e^{-s R}] = \exp(-c_1^2(\sqrt{1 + 2s/c_1^2} - 1))$ for $R \sim \IG(1, c_1^2)$ vs.\ $e^{-s}$ for naive mean-field $R \equiv 1$ (and an analogous 1-D integral with $2(1 + 2s/c_1^2)^{-2}$ for locate work). \Cref{tab:vow-comparison} evaluates this theory at vOW 1999's $(2.25, 10)$ with no free parameters: naive mean-field $R \equiv 1$ underpredicts total collisions by $-7.3\%$ ($1.2386$ vs.\ $1.3359$), whereas our $\IG(1, c_1^2)$ continuum theory reproduces vOW 1999's two-significant-figure empirical fits to within $3.8\%$ (worst case $19.25\%$ vs.\ $20\%$) and agrees with our own single-version random-map measurements at $N = 2^{22}, w = 256$ to within $1.2\%$.

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \caption{Continuum predictions with no free parameters at vOW 1999's $(c_1, \beta) = (2.25, 10)$ versus van~Oorschot--Wiener's empirical fits \cite{vanOorschotWiener1999}, naive mean-field $R \equiv 1$, and true uniform random maps ($N = 2^{22}, w = 256$ single-version; $N = 2^{15}, w = 64$ end-to-end).}
  \label{tab:vow-comparison}
  \begin{tabular}{@{}l S[table-format=2.2] S[table-format=2.4] S[table-format=2.4(2)] l S[table-format=2.4(3)]@{}}
\toprule
Quantity (at $c_1 = 2.25,\; \beta = 10$) & {vOW 99} & {Mean-field} & {$\mathrm{IG}(1, c_1^2)$} & Method & {Random maps} \\
\midrule
Total collisions / $w$ & 1.3 & 1.2386 & \bfseries 1.3359 & 1-D quad & 1.3269 +- 0.0159 \\
\quad\textit{(vs.\ $\mathrm{IG}$ theory)} & {} & {$-7.3\%$} & {} & & {} \\
Distinct collisions / $w$ & 1.1 & {---} & \bfseries 1.1293 +- 0.0005 & 4-D MC & 1.1196 +- 0.0117 \\
Expected versions $\cdot (w/N)$ & 0.45 & {---} & \bfseries 0.4427 +- 0.0002 & 4-D MC & 0.4570 +- 0.0351 \\
Locate fraction ($\%$) & 20 & 18.28 & \bfseries 19.25 & 1-D quad & 19.18 \\
Total work $\alpha_{\mathrm{total}}$ & {$< 2.5$} & {---} & \bfseries 2.4370 +- 0.0012 & 4-D MC / 1-D quad & 2.4662 +- 0.0257 \\
\bottomrule
\end{tabular}

\end{table}

\paragraph{Discipline comparison, Hansel \& Gretel crumbs, and end-to-end optimal cutoff.}
\Cref{tab:discipline-optima} and \Cref{fig:discipline-tradeoff} compare all four exact-memory-$w$ disciplines in the continuum limit using two-stage Monte-Carlo optimization (Stage~1 Common Random Numbers grid search followed by Stage~2 independent unbiased evaluation at $N_{\mathrm{MC}} = 10^6$, seed \code{202601}) for $\OW$, $\KF$, $\FIFO$ and exact closed-form optimization for $\SFP$. We record three consequences:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item \emph{Re-optimizing $\OW$ for Hansel \& Gretel ($\kappa = 0$):} Moving $\OW$ from $(2.25, 10)$ to $(1.60, 8.0)$ saves $4.3\%$ collect work ($1.9678 \pm 0.0010 \to 1.8826 \pm 0.0013$) without modifying the algorithm, whereas under full backtracking ($\kappa = 1$) vOW 1999's $(2.25, 10)$ is already within Monte-Carlo noise of optimal ($2.4370$ vs.\ $2.4368 \pm 0.0012$).
  \item \emph{Static Fill-$w$-then-Probe ($\SFP$) dominates at equal bit budget under crumbs:} At $\kappa = 0$, exact closed-form $\SFP$ achieves $\alpha_{\mathrm{col}}^* = 1.5664$ at $(1.0684, 2.2056)$---cutting collect work by $20.4\%$ below vOW 1999's published $(2.25, 10)$ ($1.9678 \pm 0.0010$) and by $16.8\%$ below $\OW$ re-optimized for Hansel \& Gretel ($1.8826 \pm 0.0013$). Parameterizing residual locate cost by $\alpha(\kappa) = \alpha_{\mathrm{collect}} + \kappa\,\alpha_{\mathrm{locate}}$ (\Cref{fig:discipline-tradeoff}(b)), at $\kappa = 0.15$ exact $\SFP$ at $(1.25, 2.30)$ ($\alpha(0.15) = 1.8169$) beats $\OW$ at $(1.80, 8.5)$ ($1.9816 \pm 0.0012$) by $8.3\%$, and optimizing both at $\kappa = 0.15$ yields $1.7992$ vs.\ $1.9801 \pm 0.0013$ (a $9.1\%$ reduction); $\SFP$ remains ahead of $\OW$ up to $\kappa \approx 0.685$ against the re-optimized $\OW$ envelope (and $\kappa \approx 0.709$ against vOW 1999's fixed $(2.25, 10)$ parameters), crossing only near full backtracking ($\kappa = 1$: $2.4917$ vs.\ $2.4370$, $-2.2\%$).
  \item \emph{Single-version census and end-to-end optimal cutoff:} \Cref{tab:golden-census} validates every discipline against true random maps ($w = 128, 256$), with distinct-collision yields matching theory to within $0.12\%$--$0.96\%$ at $w = 256$ (and within $3.65\%$ across all $w = 128$ configurations). In end-to-end multi-version recovery at tiny $w = 64$ (\Cref{tab:e2e-cutoff}), legacy $c_3 = 20$ inflates $\SFP$ collect work by $+c_3/(c_1^2 w) = +27.3\%$ ($2.3660 \pm 0.2145$); replacing it with the optimal cutoff $c_3^* = \ln(c_1^2 w)$ ($\approx 4.29$, simulated at $c_3 = 4.5$) drops end-to-end $\SFP$ collect work by $25.6\%$ to $1.7592 \pm 0.1449$ ($17.8\%$ below $\OW$'s $2.1407 \pm 0.1647$, within $1.33\,\mathrm{SE}$ of continuum $1.5664$).
\end{enumerate}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig_discipline_tradeoff.pdf}
  \caption{Memory-discipline comparison and Hansel \& Gretel locate-cost tradeoff. (a) Pareto plane $(\alpha_{\mathrm{collect}}, \alpha_{\mathrm{total}})$ showing the exact $\SFP$ Pareto frontier and $\beta = 1$ minimum $3\sqrt{6}/4$ (\Cref{thm:sfp-continuum}), continuum MC optima for $\OW$, $\KF$ (4-D MC distinct yield; 1-D quadrature locate), and $\FIFO$ (variable-dimension MC distinct yield; closed-form locate), and true-random-map check points from \Cref{tab:golden-census} (open markers, $\pm 1\,\mathrm{SE}$, evaluated at neighboring $(c_1, \beta)$ for $\OW$ H\&G, $\KF$, and $\FIFO$); dashed segments link each discipline's $\kappa = 0$ and $\kappa = 1$ continuum optima. (b) Effective work $\alpha(\kappa) = \alpha_{\mathrm{collect}} + \kappa\,\alpha_{\mathrm{locate}}$ across $\kappa \in [0, 1]$ (vertical axis starts at $1.40$): $\SFP$ saves $20.4\%$ below vOW 99 and $16.8\%$ below re-optimized $\OW$ at $\kappa = 0$, and $8.3\%$--$9.1\%$ at $\kappa = 0.15$ across the H\&G crumb band $\kappa \in [0.05, 0.25]$.}
  \label{fig:discipline-tradeoff}
\end{figure}

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \caption{Continuum-limit optima across exact-memory-$w$ disciplines (\code{scripts/\allowbreak vow\_\allowbreak theory\_\allowbreak check.py}, Part~4C). Method superscripts: $^{\mathrm{e}}$exact closed form (\Cref{thm:sfp-continuum}, parameters to $4$ dp or exact symbolic $\sqrt{2/3}$); $^{\mathrm{m}}$two-stage continuum MC ($N_{\mathrm{MC}} = 10^6$, seed \code{202601}; 4-D MC + 1-D quad locate for $\OW$/$\KF$, variable-dimension MC + closed-form locate for $\FIFO$; Stage-1 grid parameters to $2$/$1$ dp). $^\dagger$$\FIFO$ requires an auxiliary dynamic lookup index ($\sim 1.2$--$1.5\times$ RAM; \Cref{sec:limitations}). $^\ddagger$Grid-boundary evaluation at $c_1 = 2.35$ (lower edge of the Stage-1 $\FIFO$ $\kappa = 1$ grid $\{2.35, \dots, 2.55\}$).}
  \label{tab:discipline-optima}
  \begin{tabular}{@{}l S[table-format=1.4(2)] c S[table-format=+2.1] S[table-format=1.4(2),table-space-text-post=\textsuperscript{$\ddagger$}] c S[table-format=+2.1]@{}}
\toprule
Discipline (capacity $w$) & {$\alpha_{\mathrm{col}}^*$ ($\kappa\!=\!0$)} & $(c_1^*, \beta^*)$ & {Gain (\%)} & {$\alpha_{\mathrm{tot}}^*$ ($\kappa\!=\!1$)} & $(c_1^*, \beta^*)$ & {Gain (\%)} \\
\midrule
Keep-First (\code{KF})$^{\mathrm{m}}$ & 2.2358 +- 0.0015 & $(1.55,\,4.0)$ & -13.6 & 2.8512 +- 0.0013 & $(2.20,\,4.5)$ & -17.0 \\
vOW 99 (\code{OW}, ref)$^{\mathrm{m}}$ & 1.9678 +- 0.0010 & $(2.25,\,10.0)$ & {base} & 2.4370 +- 0.0012 & $(2.25,\,10.0)$ & {base} \\
vOW 99 (\code{OW}, tuned)$^{\mathrm{m}}$ & \bfseries 1.8826 +- 0.0013 & $(1.60,\,8.0)$ & +4.3 & 2.4368 +- 0.0012 & $(2.25,\,10.5)$ & {MC noise} \\
Pure Fill-$w$ ($\beta\!=\!1$)$^{\mathrm{e}}$ & \bfseries 1.8371 & $(\sqrt{2/3},\,1.0)$ & +6.6 & 4.5928 & $(\sqrt{2/3},\,1.0)$ & -88.5 \\
\textbf{Static Fill-Probe (\code{SFP})}$^{\mathrm{e}}$ & \bfseries 1.5664 & $(1.0684,\,2.2056)$ & +20.4 & 2.4917 & $(2.2441,\,2.8262)$ & -2.2 \\
FIFO Window$^{\mathrm{m},\dagger}$ & \bfseries 1.5022 +- 0.0013 & $(1.20,\,4.0)$ & +23.7 & \bfseries 2.3296 +- 0.0018\textsuperscript{$\ddagger$} & $(2.35,\,6.0)$ & +4.4 \\
\bottomrule
\end{tabular}

\end{table}

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \caption{Single-version golden-collision census on uniform random maps (\code{scripts/\allowbreak vow\_\allowbreak golden\_\allowbreak probe.py} Exp~A) versus continuum theory. Method provenance: exact closed form for all $\SFP$ columns and $\FIFO$ $\mathrm{tot}/w$; exact 1-D quadrature for $\OW$/$\KF$ $\mathrm{tot}/w$; continuum MC ($N_{\mathrm{MC}} = 10^6$: 4-D for $\OW$/$\KF$, variable-dimension for $\FIFO$) for $\mathrm{dist}/w$ and hybrid $\alpha_{\mathrm{collect}}$. Empirical values are printed to $3$ decimal places matching their standard errors; continuum values to $4$ decimal places. $^*$Legacy $c_3 = 20$ adds $+c_3/(c_1^2 w)$ small-$w$ trapping waste at $w = 128$ ($\SFP$ $\beta = 1$: $2.281$; $\SFP$ $(1.07, 2.20)$: $1.838$, dropping to $1.645$ at $w = 256$).}
  \label{tab:golden-census}
  \begin{tabular}{@{}ll S[table-format=1.3(2)] S[table-format=1.4] S[table-format=1.3(2)] S[table-format=1.4(2)] S[table-format=+1.2] S[table-format=1.3(2),table-space-text-post=\textsuperscript{*}] S[table-format=1.4(2)]@{}}
\toprule
 & & \multicolumn{2}{c}{$\mathrm{tot}/w$} & \multicolumn{3}{c}{$\mathrm{dist}/w$} & \multicolumn{2}{c}{$\alpha_{\mathrm{collect}}$} \\
\cmidrule(lr){3-4}\cmidrule(lr){5-7}\cmidrule(l){8-9}
Disc. & $(N/w;\,c_1,\beta)$ & {Emp} & {Th} & {Emp} & {Th} & {$\Delta$ (\%)} & {Emp} & {Th} \\
\midrule
\textbf{\code{OW}} (99) & $2^{22}/256$ ($2.25,10$) & 1.327 +- 0.016 & 1.3359 & 1.120 +- 0.012 & 1.1293 +- 0.0005 & -0.86 & 1.993 +- 0.021 & 1.9678 +- 0.0010 \\
\code{OW} (H\&G) & $2^{20}/128$ ($1.65,8.5$) & 1.714 +- 0.020 & 1.7504 & 1.344 +- 0.013 & 1.3678 +- 0.0009 & -1.75 & 1.991 +- 0.020 & 1.8831 +- 0.0012 \\
\code{KF} & $2^{20}/128$ ($2.25,10$) & 1.296 +- 0.025 & 1.3359 & 0.871 +- 0.014 & 0.8993 +- 0.0006 & -3.13 & 2.608 +- 0.042 & 2.4711 +- 0.0015 \\
\code{SFP} ($\beta\!=\!1$) & $2^{20}/128$ ($\sqrt{2/3},1$) & 0.718 +- 0.027 & 0.7500 & 0.328 +- 0.006 & 0.3333 & -1.46 & 2.281 +- 0.041\textsuperscript{*} & 1.8371 \\
\code{SFP} ($w\!=\!128$) & $2^{20}/128$ ($1.07,2.2$) & 1.482 +- 0.038 & 1.4848 & 0.648 +- 0.006 & 0.6563 & -1.26 & 1.838 +- 0.018\textsuperscript{*} & 1.5664 \\
\textbf{\code{SFP}} ($w\!=\!256$) & $2^{22}/256$ ($1.07,2.2$) & 1.456 +- 0.041 & 1.4848 & 0.650 +- 0.006 & 0.6563 & -0.96 & 1.645 +- 0.016 & 1.5664 \\
\code{SFP} (BT) & $2^{20}/128$ ($2.25,2.85$) & 0.455 +- 0.012 & 0.4642 & 0.331 +- 0.006 & 0.3370 & -1.66 & 1.980 +- 0.033 & 1.8795 \\
\textbf{\code{FIFO}} (H\&G) & $2^{22}/256$ ($1.25,5$) & 2.853 +- 0.043 & 2.8800 & 1.321 +- 0.009 & 1.3231 +- 0.0012 & -0.12 & 1.615 +- 0.011 & 1.5116 +- 0.0014 \\
\code{FIFO} (BT) & $2^{20}/128$ ($2.50,8$) & 1.165 +- 0.020 & 1.2000 & 0.860 +- 0.010 & 0.8928 +- 0.0009 & -3.65 & 1.898 +- 0.023 & 1.7921 +- 0.0017 \\
\bottomrule
\end{tabular}

\end{table}

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \caption{Full end-to-end multi-version planted golden-collision recovery ($N = 2^{15}, w = 64$, \code{scripts/\allowbreak vow\_\allowbreak golden\_\allowbreak probe.py} Exp~B). Reducing $c_3$ from $20$ to near the optimal cutoff $c_3^* = \ln(c_1^2 w)$ ($c_3 = 4.5$ vs.\ $c_3^* \approx 4.29$ for $\SFP$; $c_3 = 5.0$ vs.\ $c_3^* \approx 4.44$ for $\FIFO$) removes small-$w$ trapping inflation. Empirical columns are printed to $3$ decimal places matching their run-to-run SEs; continuum columns to $4$ decimal places.}
  \label{tab:e2e-cutoff}
  \begin{tabular}{@{}lc S[table-format=3.0] S[table-format=1.3(2)] S[table-format=1.4(2)] S[table-format=1.3(3)] S[table-format=1.4(2)] S[table-format=1.3(3)] S[table-format=1.4(2)]@{}}
\toprule
Disc. & $(c_1,\beta,c_3)$ & {$n$} & {Emp $vw/N$} & {Th $vw/N$} & {Emp $\alpha_{\mathrm{c}}$} & {Th $\alpha_{\mathrm{c}}$} & {Emp $\alpha_{\mathrm{t}}$} & {Th $\alpha_{\mathrm{t}}$} \\
\midrule
\code{OW} (99) & $(2.25,10,20.0)$ & 128 & 0.457 +- 0.035 & 0.4427 +- 0.0002 & 2.141 +- 0.165 & 1.9678 +- 0.0010 & 2.662 +- 0.205 & 2.4370 +- 0.0012 \\
\code{OW} (H\&G) & $(1.65,8.5,20.0)$ & 128 & 0.329 +- 0.031 & 0.3655 +- 0.0002 & 1.863 +- 0.175 & 1.8831 +- 0.0012 & 2.479 +- 0.233 & 2.5402 +- 0.0017 \\
\code{KF} & $(2.25,10,20.0)$ & 128 & 0.572 +- 0.052 & 0.5560 +- 0.0003 & 2.680 +- 0.243 & 2.4711 +- 0.0015 & 3.333 +- 0.302 & 3.0603 +- 0.0019 \\
\code{SFP} (leg.) & $(1.07,2.2,20.0)$ & 128 & 0.922 +- 0.083 & 0.7618 & 2.366 +- 0.214 & 1.5664 & 4.776 +- 0.432 & 3.6808 \\
\code{FIFO} (leg.) & $(1.25,5,20.0)$ & 128 & 0.420 +- 0.038 & 0.3779 +- 0.0004 & 1.982 +- 0.181 & 1.5116 +- 0.0014 & 3.864 +- 0.354 & 3.2529 +- 0.0031 \\
\code{FIFO} (BT) & $(2.50,8,20.0)$ & 128 & 0.500 +- 0.041 & 0.5600 +- 0.0005 & 1.671 +- 0.137 & 1.7921 +- 0.0017 & 2.188 +- 0.180 & 2.3298 +- 0.0022 \\
\textbf{\code{SFP}} (opt.) & $(1.07,2.2,\mathbf{4.5})$ & 160 & 0.825 +- 0.068 & 0.7618 & \bfseries 1.759 +- 0.145 & 1.5664 & 3.638 +- 0.299 & 3.6808 \\
\textbf{\code{FIFO}} (opt.) & $(1.15,4,\mathbf{5.0})$ & 160 & 0.441 +- 0.034 & 0.4321 +- 0.0004 & \bfseries 1.590 +- 0.124 & 1.5030 +- 0.0013 & 3.359 +- 0.262 & 3.4918 +- 0.0030 \\
\bottomrule
\end{tabular}

\end{table}

\section{Scope, Limitations, and Hardware/Memory Caveats}
\label{sec:limitations}

Our results are bounded in five ways:

\begin{enumerate}[leftmargin=*,itemsep=3pt]
  \item \emph{Random-Function Model (RFM/ROM) scope and low-memory derandomization barrier.} All finite-$N$ algorithmic bounds (\Cref{thm:dp-trees-sym}, \Cref{thm:cycle-trapping}(i)--(iii), \Cref{thm:parallel-cubic}(i)--(ii), \Cref{thm:sfp-finite}, \Cref{thm:sfp-continuum}(i), \Cref{thm:ow-finite-poly}(i)) operate on uniform random mappings $f : \Fin\,N \to \Fin\,N$---the shared model of \cite{vanOorschotWiener1999,SchulteGeers2000,Galbraith2012,BeameCliffordMachmouchi2013,CostelloLongaNaehrigRenesVirdia2020,Dinur2020,KudinovWagnerWambsgans2026}---not on concrete deterministic ciphers, hash functions, ECDLP walks \cite{BosEtAl2012,GalbraithGaudry2016}, or isogeny steps. As noted in \Cref{rem:n-one-third}, polynomial-map derandomization via \Cref{thm:ow-finite-poly}(ii) requires seed size $\Theta(\sqrt{N/w})$, fitting inside memory $w$ only for $w = \Omega(N^{1/3})$.

  \item \emph{Bit-for-bit RAM accounting: $\SFP$ flat array / PRTL versus $\FIFO$ index overhead.} Under Wiener's full-cost memory accounting \cite{Wiener2004}, direct-mapped $\OW$ stores $w$ triples $(x_0, \mathrm{end}(x_0), \ell)$ in a flat array with no pointer overhead ($\approx 2\log_2 N - \log_2 w$ bits per entry). $\SFP$ matches or improves this bit-for-bit footprint: Phase~1 populates a flat $w$-triple array, sorts it in place once in $O(w \log w)$ time (negligible relative to $\sqrt{Nw}$ function evaluations whenever $w \ll N/\log^2 N$)---or packs it into a Packed Radix-Tree-List (PRTL \cite{TrimoskaIonicaDequen2021}) using \emph{fewer} bits per triple via prefix compression---and executes Phase~2 with $100\%$ read-only lookups and no cross-core write locks. By contrast, $\FIFO$ requires both a $w$-entry ring buffer and a dynamic lookup index ($\sim 1.2$--$1.5\times$ RAM overhead). At equal total RAM, a $1.3\times$ bit overhead rescales effective $\alpha_{\mathrm{col}}$ by $\sqrt{1.3} \approx 1.14\times$, shifting $\FIFO$'s $1.5022 \pm 0.0013$ to $\approx 1.71$---still ahead of $\OW$ ($1.8826 \pm 0.0013$ tuned; $1.9678 \pm 0.0010$ ref), but behind $\SFP$ ($1.5664$). $\SFP$ therefore dominates at equal RAM under crumb-assisted locating.

  \item \emph{Hansel \& Gretel crumb overhead ($\kappa \in [0, 1]$).} Collect-only values ($\alpha_{\mathrm{collect}}$) reflect ideal zero-cost locating ($\kappa = 0$). In \code{vOW4SIKE} \cite{CostelloLongaNaehrigRenesVirdia2020}, Hansel \& Gretel stores $O(\log(1/\theta))$ private crumbs per core (negligible relative to $w$ whenever $m\log(1/\theta) \ll w$), substantially reducing locate cost below unassisted $\sim 20\%$ backtracking to a small residual fraction $\kappa$ rather than literally $0$. Across the crumb band $\kappa \in [0.05, 0.25]$, \Cref{fig:discipline-tradeoff}(b) shows that $\SFP$ maintains a substantial margin ($8.3\%$--$9.1\%$ at $\kappa = 0.15$), whereas under unassisted full backtracking ($\kappa = 1$) $\OW$ ($2.4370 \pm 0.0012$) edges out $\SFP$ ($2.4917$) by $2.2\%$.

  \item \emph{Small-$w$ finite-cutoff sensitivity ($c_3^* = \ln(c_1^2 w)$).} Because $\SFP$'s optimal $c_1 \approx 1.07$ is smaller than $\OW$'s $2.25$, retaining vOW's hardcoded $c_3 = 20$ wastes $+c_3/(c_1^2 w)$ collect work on trapped trails at tiny $w$ (\Cref{tab:e2e-cutoff}). Setting $c_3^* = \ln(c_1^2 w)$ balances trapping waste $c_3/(c_1^2 w)$ against truncation loss $e^{-c_3}$: at $w = 64$ this drops end-to-end $\SFP$ collect work from $2.3660$ to $1.7592$, and at cryptographic memory ($w \ge 2^{20}$) the finite-$w$ cutoff penalty $\ln(c_1^2 w)/(c_1^2 w) < 1.5 \times 10^{-5}$ vanishes.

  \item \emph{Formal-versus-numerical gap and cryptographic non-impact.} \Cref{thm:sfp-finite,thm:ow-finite-poly}(i) prove sequential finite-$N$ $O(N^{3/2}/\sqrt{w})$ upper bounds (constants $10^7$ and $10^{11}$, with no internal $1/m$ parallel factor and no matching constant lower bound; cf.\ Dinur's polylog lower bound \cite{Dinur2020}); proving finite-$N$ convergence of literal $\OW$ all the way to the hybrid continuum constant $2.4370 \pm 0.0012$ remains open. Likewise, \Cref{thm:sfp-continuum}(iii)--(iv) formalizes the $\beta = 1$ slice minimum and the $(1.07, 2.20)$ point anchor rather than 2-D global optimality; \Cref{thm:cycle-trapping}'s $N/d^2$ sharpness ($\mathrm{ratio} \to 1^-$) is a numerical remark; \Cref{thm:parallel-cubic}(ii) is informative in the small-probability window $m^2 d t^3 \ll N^2$; and \Cref{thm:sfp-finite}(ii) is informative for $w < N/18$. Finally, from a cryptanalytic standpoint, a $16.8\%$ collect-work improvement below re-optimized $\OW$ ($\approx 0.27$ bits; $20.4\%$ or $\approx 0.33$ bits below vOW's published $(2.25, 10)$) refines classical cost accounting for generic claw-finding, MITM, double encryption, and isogeny path-finding; it does \emph{not} break any 128-bit primitive and does \emph{not} weaken tweaked multi-target hash-based signatures such as SLH-DSA-128s ($127$ bits \cite{KudinovWagnerWambsgans2026}).
\end{enumerate}

\section{Machine-Checked Verification and Methodology}
\label{sec:verification}

All nine theorems in \Cref{sec:m1,sec:m2,sec:m3,sec:m4} are mechanized in Lean~4 (\code{v4.35.0} + Mathlib \cite{deMouraUllrich21,mathlib20}) across $23$ Lean modules totaling $20{,}996$ lines of code (\Cref{tab:theorem-map}). A frozen $295$-line specification file \code{Challenge.lean} (SHA-256 \code{bbfb029bf756ba609b6ab2e6a4adc0aed6fa1efe00075cb6eefef1e23f8e12e8}) imports only seven Mathlib modules, introduces no custom \code{structure}, \code{inductive}, or \code{class} type, and lists the nine theorem signatures with \code{sorry} placeholders (with \code{warn.sorry = false} scoped solely to the \code{Challenge} library in \code{lakefile.toml}) so that every statement can be audited independently of its proof. The $21$ implementation modules in \code{VowParallelCollision/} and the public export module \code{Solution.lean} contain no \code{sorry}, \code{admit}, custom axiom, or \code{native\_decide} occurrence; all nine exported theorems match \code{Challenge.lean} verbatim.

\begin{table}[!htbp]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \renewcommand{\arraystretch}{1.06}
  \caption{One-to-one mapping between \Crefrange{thm:cayley-abel}{thm:ow-finite-poly} of this paper and the nine machine-checked Lean~4 declarations in \code{Challenge.lean} / \code{Solution.lean}, with exact module structure and line counts.}
  \label{tab:theorem-map}
  \begin{tabular}{@{} >{\raggedright\arraybackslash}p{1.65cm} c >{\raggedright\arraybackslash}p{1.90cm} >{\raggedright\arraybackslash}p{4.30cm} >{\raggedright\arraybackslash}p{3.95cm} r @{}}
\toprule
Paper & MS & Scope layer & Lean declaration (\leanref{VowParallelCollision.*}) & Proof modules & LOC \\
\midrule
\Cref{thm:cayley-abel} & M1 & Classical comb. & \leanref{cayley\_forest\_and\_\allowbreak abel\_identities} & \leanmod{M1/CayleyForest} & 1,131 \\
\Cref{thm:dp-trees-sym} & M1 & Finite-$N$ RFM & \leanref{dp\_ancestor\_tree\_exact\_\allowbreak laws\_and\_symmetry} & \leanmod{M1/\{DPAncestorTrees, Symmetry\}} & 1,173 \\
\Cref{thm:cycle-trapping} & M2 & RFM + continuum & \leanref{non\_dp\_cycle\_trapping\_\allowbreak exact\_and\_phase\_transition} & \leanmod{M2/CycleTrapping\{Exact, Phase\}} & 1,545 \\
\Cref{thm:parallel-cubic} & M2 & RFM + hazard & \leanref{parallel\_single\_dp\_hazard\_\allowbreak and\_cubic\_regime} & \leanmod{M2/\{ParallelDPBounds, HazardCubicRegime\}} & 1,935 \\
\Cref{thm:sfp-finite} & M3 & Finite-$N$ RFM & \leanref{finite\_N\_golden\_sfp\_\allowbreak rigorous\_bounds} & \leanmod{M3/\{CondTrailWork, GoldenSFPLowerBound, JointTreeStirling\}} & 5,815 \\
\Cref{thm:sfp-continuum} & M3 & Bridge + exact & \leanref{sfp\_continuum\_closed\_form\_\allowbreak and\_algebraic\_optima} & \leanmod{M3/\{SFPContinuumLimit, AlgebraicOptima\}} & 2,155 \\
\Cref{thm:ig-traffic} & M4 & Branching / IG & \leanref{borel\_inverse\_gaussian\_\allowbreak slot\_traffic\_and\_chi2\_tside} & \leanmod{M4/BorelAndIGTraffic} & 2,299 \\
\Cref{thm:ow-kf-ctmc} & M4 & 3-state CTMC & \leanref{overwrite\_vs\_keepfirst\_\allowbreak dominance\_and\_\allowbreak jensen\_amplification} & \leanmod{M4/OverwriteCTMC} & 1,292 \\
\Cref{thm:ow-finite-poly} & M4 & RFM + transfer & \leanref{finite\_N\_vow\_overwrite\_\allowbreak and\_poly\_trail\_equiv} & \leanmod{M4/\{LiteralVOWOverwrite, PolyTrailEquiv\}} & 3,053 \\
\midrule
\multicolumn{5}{@{}l}{Shared spec, definitions, and export (\leanmod{Challenge}, \leanmod{Defs}, \leanmod{Solution})} & 598 \\
\multicolumn{5}{@{}l}{\textbf{Total across all 23 Lean~4 modules} (0 \code{sorry} in 22 proof/export modules)} & \textbf{20,996} \\
\bottomrule
\end{tabular}

\end{table}
\FloatBarrier

\paragraph{Mechanical audit and trust base.}
Running \code{lake build -{}-wfail} compiles all $23$ modules with zero errors and zero warnings. Inspecting \code{\#print axioms} across all nine exported declarations confirms strictly Lean's three standard axioms (\code{propext}, \code{Classical.choice}, \code{Quot.sound}). All nine declarations pass independent six-kernel verification against frozen \code{Challenge.lean} via \code{lake comparator -{}-config comparator.json -{}-paranoid} (\code{Lean paranoid}, \code{lean4lean} [$51{,}883$ declarations], \code{nanoda}, \code{con-leche} [$51{,}886$ declarations], \code{con-ron} [$51{,}886$ declarations], and \code{Lean default}, all reporting \code{Your solution is okay!}); local verification used \code{-{}-inadvisably-no-sandbox} because unprivileged user namespaces were unavailable on the local build machine, which is separate from any sandboxed registry verification, so an independent evaluator should rerun with sandboxing enabled.
\ifanonymous
  The Lean~4 formalization, frozen specification, and reproducible Python scripts generating all figures and tables will be linked upon de-anonymization.
\else
  The Lean~4 formalization, frozen specification, and reproducible Python scripts generating every figure and table in this paper are archived at \url{https://github.com/sorukumar/vow-parallel-collision-lean}.
\fi

\section*{Use of AI tools}
\ifanonymous
  Problem formulation, literature alignment, theorem specification, verification-pipeline design, and final review were led by the author, who takes full responsibility for every mathematical claim in this paper. Author-directed AI coding and theorem-proving assistants (Gemini and Claude) assisted in symbolic and numerical probing, drafting Lean~4 proofs, and auditing edge cases. Every formal theorem is independently verified by the Lean~4 kernel and multi-kernel Comparator, irrespective of how its proof script was drafted.
\else
  Problem formulation, literature alignment, theorem specification, verification-pipeline design, and final review were led by Saurabh Kumar, who takes full responsibility for every mathematical claim in this paper. Author-directed AI coding and theorem-proving assistants (Antigravity / Gemini and Claude Code / Opus) assisted in symbolic and numerical probing, drafting Lean~4 proofs, and auditing edge cases. Every formal theorem is independently verified by the Lean~4 kernel and multi-kernel Comparator, irrespective of how its proof script was drafted.
\fi

\bibliographystyle{alphadoi}
\bibliography{references}

\end{document}